\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Hasse norm theorem for cyclic extensions of odd prime degree over Q},pdfauthor={Thierry Coquand}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\divi}{\operatorname{div}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\PP}{\mathcal P}
\title{The Hasse norm theorem for cyclic extensions\\
of odd prime degree over $\Q$}
\author{Thierry Coquand}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove the Hasse norm theorem constructively for cyclic extensions
of $\Q$ of odd prime degree in Abel's presentation. We specify how
many digits of the local solutions suffice. If the exponent and
residue tests missed an obstruction, a table of periods would give
at most $cX$ pairs of effective divisors away from a fixed set of
primes with product of norms at most $X$. For one explicit $X$ we
construct more than $cX$ pairs. This uses neither zeta functions nor
prime density theorems. The appendices adapt the count to cyclic
extensions of prime degree over any number field and deduce
constructively the injectivity part of the Albert--Brauer--Hasse--Noether
theorem.
\end{abstract}

\section{The norm equation}

Let $L/\Q$ be a cyclic extension of odd prime degree $n$.
Write $\OO$ for its ring of integers and choose a generator $\sigma$
of its Galois group. Given $b\in\Q^\times$, we seek $w\in L^\times$
with $N(w)=w\sigma(w)\cdots\sigma^{n-1}(w)=b$.
Following Abel~\cite[Theorem IV]{Abel}, we describe $L$ by the
minimal polynomial $F$ of a generator $\alpha$ and a polynomial
$\theta\in\Q[X]$ expressing a second root $\sigma(\alpha)=\theta(\alpha)$.
Section~\ref{sec:abel} shows that in prime degree this presentation
is equivalent to cyclicity.

Write $b=\varepsilon u/d$ with $\varepsilon=\pm1$ and $u,d$ positive
integers. A \emph{local witness} at a rational prime $\ell$ consists
of an integer $e\ge0$ and elements $x_k\in\OO$ for $k\ge0$ satisfying
\begin{equation}\label{point}
 x_j\equiv x_k\pmod{\ell^k\OO}\quad(j\ge k),\qquad
 dN(x_k)\equiv\varepsilon u\ell^{en}\pmod{\ell^k\OO}.
\end{equation}
This describes a solution in $L\otimes_\Q\Q_\ell$ with denominator
$\ell^e$ (Section~\ref{sec:integers}). Reading $k$ digits means taking
each of the $n$ integral coordinates of $x_k$ modulo $\ell^k$.

\begin{theorem}\label{main}
Let $L/\Q$ be cyclic of odd prime degree $n$. A nonzero rational
number $b$ is a norm from $L$ if and only if it has a local witness
at every rational prime. From Abel's presentation of $L$ one can
compute a positive integer $M$ such that witnesses at the primes
dividing $ud^{n-1}M$ suffice to find the rational coefficients
of a solution $w$ in the basis $1,\alpha,\ldots,\alpha^{n-1}$.
\end{theorem}

Hasse~\cite[p.~64]{Hasse} credits Hilbert and Furtwängler with the
prime-degree case and proves the theorem for arbitrary cyclic degree.
Can we distribute the prime exponents of $|b|$ among the places of $L$
so that a single element realises them? If $s$ primes ramify, we
take $M$ to be the product of $s-1$ of them and test residues there.

The same count of pairs occurs twice. Here a missing residue answer
would give us two translated coordinates in a table of periods.
In Appendix~\ref{app:fields} an element which is not a $p$-th power
gives an extension by a $p$-th root. If all the primes under consideration split
completely, we could choose two primes above each one. In both
arguments we could record the exponents of two divisors separately
and obtain the same impossible linear bound on the number of pairs.

\newpage
\section{Abel's presentation of a cyclic extension}\label{sec:abel}

Given $L/\Q$ and $\sigma$ as above, choose $\alpha$ moved by
$\sigma$. Its degree divides $n$ by multiplication of bases in a
tower, and is greater than one. Thus $L=\Q(\alpha)$. Let $F$ be
the minimal polynomial of $\alpha$. Expressing $\sigma(\alpha)$
on the power basis gives a polynomial $\theta$ of degree less than
$n$. Since $\sigma$ fixes the coefficients of $F$, we have
\[
         F(\theta(X))\equiv0\pmod F,\qquad
         \theta(X)\not\equiv X\pmod F .
\]

Conversely, take a monic irreducible $F\in\Q[X]$ of prime degree
$n$ and a polynomial $\theta$ satisfying these two conditions.
Put $L=\Q[X]/(F)$ and $\alpha=X\bmod F$.
Evaluation at $\theta(\alpha)$ induces a unital endomorphism $\sigma$
of $L$. It is injective since $L$ is a field and surjective by finite
dimension. The field operations are effective. In particular,
multiplication by a nonzero reduced polynomial has zero kernel, so
solving a rational linear system gives its inverse.

\begin{lemma}
The first positive return of $\alpha$ under $\sigma$ is at $n$.
\end{lemma}
\begin{proof}
The first $n+1$ iterates, starting at $\alpha$, are roots of $F$.
Two coincide, since successive division by linear factors bounds
the number of distinct roots by the degree. Cancel the common
initial power of $\sigma$ and find the least positive return $m$
by search. Then $\sigma^m=1$ on $L$, and $m>1$.

Write $\operatorname{tr}$ for the matrix trace of a rational linear
map on $L$. For $s=\sigma^j$, $0<j<m$, let $T$ be multiplication by
$\alpha$ and put $A(y)=s(y)/(s(\alpha)-\alpha)$. Then
\[
              AT-TA=s,\qquad \operatorname{tr}(s)=0.
\]
Indeed the two double sums for the traces of $AT$ and $TA$ agree
after interchanging the indices. Thus
\[
            P=\frac1m\sum_{j=0}^{m-1}\sigma^j,\qquad
            P^2=P,\qquad \operatorname{tr}(P)=n/m.
\]
A projection has integer trace, since a basis of its image followed
by one of its kernel diagonalises it. Hence $m\mid n$ and $m=n$.
\end{proof}

Thus the powers of $\sigma$ give $n$ distinct roots of $F$ in $L$.
Every automorphism is determined by the image of $\alpha$, so
$L/\Q$ is cyclic with generator $\sigma$.
The fixed elements are exactly $\Q$. Indeed, if $g(\alpha)$ is fixed
and $\deg g<n$, then $g(X)-g(\alpha)$ vanishes at all $n$ distinct
conjugates of $\alpha$, so $g$ is constant. In particular the norm and
the sum $\Tr(x)=\sum_i\sigma^i x$ are rational. The matrix of the
$n$ evaluations on the power basis is a Vandermonde matrix and is
invertible. It diagonalises multiplication by $x$, with diagonal
entries $\sigma^i x$. This identifies $N$ with the determinant norm.

\paragraph{Real comparisons.}
For $F=X^n+\sum_{i<n}a_iX^i$, the values at
$\pm(1+\sum_i|a_i|)$ have opposite signs, by the leading term.
Bisect over the rationals, keeping the signs at the two ends.
The lengths tend to zero and the endpoint evaluations of $F$ tend
to the same value, necessarily zero. To determine the sign of a
nonzero $g(\alpha)$, compute $h$ with $gh=1\bmod F$. At the
endpoints $gh$ tends to $1$ and $h$ stays bounded. Thus $g$ stays
away from zero. Rational interval evaluation of $g$ eventually
separates it from zero, since the width tends to zero by induction
on the polynomial operations. This gives one real embedding.
Composing with $\sigma^i$ gives all $n$. Over $\R$ the evaluation
matrix identifies the algebra with $\R^n$, so the real norm is onto.

\newpage
\section{Computing the ring of integers}\label{sec:integers}

An element $y$ is integral if it preserves by multiplication a
finitely generated $\Z$-submodule of $L$ containing $1$. A monic
integer equation gives such a module by taking powers. Conversely,
write multiplication on a list of generators as an integer matrix
$A$. The adjugate identity for $yI-A$ shows that its determinant
annihilates every generator, hence $1$. This gives a monic equation.
The products of two lists of generators show closure under sums and
products. Negation and conjugation also preserve integrality.
A rational algebraic integer is an integer, by substituting a reduced
fraction into its monic equation. In particular $\Tr(y),N(y)\in\Z$
for integral $y$.

Choose an integer $c>0$ clearing the coefficients of $F$, and put $a=c\alpha$.
Then $c^n F(X/c)$ is monic integral. The lattice
$R=\Z[a]$ has basis $1,a,\ldots,a^{n-1}$. Its trace dual is
\[
 R^*=\{y\in L:\Tr(ya^i)\in\Z\text{ for }0\le i<n\}.
\]
The trace matrix is the transpose of the evaluation matrix times
that matrix, so is invertible. Inverting it gives a basis of $R^*$
and a positive integer $h$ with
$R\subseteq\OO\subseteq R^*\subseteq h^{-1}R$.

\begin{lemma}
One can decide membership in $\OO$ and compute an integral basis.
\end{lemma}
\begin{proof}
Test $1,y,\ldots,y^{h^n}$ for membership in $R^*$. A failure rules
out integrality. Otherwise two powers $y^i,y^j$, $i<j$, agree
modulo $R$, since $h^{-1}R/R$ has $h^n$ elements. The module
$\sum_{k<j}Ry^k$ contains $1$ and is stable under $y$, since
$y^j\in y^i+R$. This proves the test.

Test one representative of each coset of $R$ in $h^{-1}R$.
Membership is constant on a coset. The accepted representatives
together with a basis of $R$ generate $\OO$. Multiply the list by
$h$ and use the Euclidean algorithm on its first coordinates to
obtain a positive gcd in one column and zeros in all others. Repeat
on the remaining columns and coordinates, deleting zero columns.
The Euclidean steps are invertible integer column operations and
preserve the span. Full rank gives $n$ pivots. Dividing by $h$
now gives the desired basis $b_1,\ldots,b_n$.
\end{proof}

\paragraph{The local equation.}
Define $\Z_\ell$ as the ring of compatible rows of integers modulo
$\ell^k$, with arithmetic at each precision, and put
$\Q_\ell=\Z_\ell[1/\ell]$. An integer prime to $\ell$ is invertible
in $\Z_\ell$ by the Euclidean algorithm at every precision.
One can cancel $\ell^j$ in a row by reading precision $k+j$ to
recover precision $k$.

A compatible row modulo $\ell^k\OO$ amounts, on the basis $b_i$,
to $n$ such integer rows. Multiplication uses the integral table for
the $b_i$. After inverting $\ell$ this is the multiplication table
of $L\otimes_\Q\Q_\ell$. Every element has the form $\ell^{-e}x$
for one compatible integral row $x$, by taking a common denominator.
The conjugations preserve all congruences and their product computes
the norm also after scalar extension, since the determinant identity
holds polynomially in the coordinates. Consequently
\[
        N(\ell^{-e}x)=\varepsilon u/d
        \quad\Longleftrightarrow\quad
        d N(x)=\varepsilon u\ell^{en}\ \text{in }\Z_\ell .
\]
Reading the right side at each precision gives exactly \eqref{point}.

\newpage
\section{The places over a rational prime}\label{sec:places}

We want to read the exponent of $\ell$ in a norm from the
factorisation of an element upstairs. For example, when a polynomial
splits into distinct linear factors modulo $\ell$, evaluating at
each root gives a separate test for divisibility. We need tests
which still work with repeated factors and with the integral basis
of Section~\ref{sec:integers}. We will find them in a single finite
multiplication table.

Fix a rational prime $\ell$. Put $B=\Z_{(\ell)}$, the rationals with
denominator prime to $\ell$, and $A=B\OO$. The elements of $A$ are
exactly those integral over $B$. Indeed, given a monic equation over
$B$, multiply its root by a common denominator prime to $\ell$ to
obtain an integral element. Conversely one may divide the root of
a monic integer equation by such a denominator. Thus $A\cap\Q=B$.
In particular $A$ has basis $b_i$ over $B$ and membership is decided
by the denominators of the coordinates. For $x\ne0$ in $A$ put
\[
             H(x)=v_\ell(N(x)),
\]
where $v_\ell$ counts factors of $\ell$ in the numerator minus those
in the denominator. This is nonnegative and additive on products.
It vanishes precisely on units of $A$, since the other conjugates
divided by $N(x)$ give $x^{-1}$ when $N(x)$ is a unit of $B$.

Compute the finite ring $S=A/\ell A$ on the basis $b_i$ modulo
$\ell$. A unit of $S$ lifts to a unit of $A$. Indeed, if
$xy\equiv1\bmod\ell A$ then $N(x)N(y)\equiv1\bmod\ell B$, so
$H(x)=0$.

\paragraph{Extracting the fields.}
Call $t\in S$ simple if $t\ne0$ and every nonzero $tx$
has a multiple equal to $t$. Every nonzero element has a simple
multiple, by choosing a nonzero multiple with the smallest number of
multiples. For each distinct kernel $I_i$ of multiplication by a
simple $t_i$, the ring $k_i=S/I_i$ is a field. In fact $t_ix\ne0$
gives $t_ixy=t_i$ for some $y$, so $xy-1\in I_i$. For a concrete
example, in $\F_\ell[T]/(T^2)$ every simple element is a nonzero
multiple of $T$, and its kernel is $(T)$. The table has nilpotents
but this test gives just one field, $\F_\ell$. In a product of two
fields the simple elements have exactly one nonzero entry. Their
kernels give the two projections.

Call an element \emph{good at $i$} if its image in $k_i$ is nonzero.
An element good everywhere is a unit, since any nonzero element
annihilated by it would have a simple multiple annihilated by it.
Thus multiplication on $S$ is injective and hence surjective.
The ideals $I_i$ are maximal, so for each $j\ne i$ we can choose
an element of $I_j$ with image $1$ in $k_i$. Multiply these choices
and lift to $a_i\in A$. Its images are $1$ at $i$ and $0$ elsewhere.

\paragraph{Which denominators may we ignore?}
At index $i$ we want to allow division by any element good there,
even if it vanishes at another index. The resulting subring $V_i$
has a useful property. Any two nonzero elements are comparable
for divisibility in it, since we can apply the next lemma to their
quotient. We include the details because this comparison will make
it possible to find a smallest divisor by a finite search.

\begin{lemma}\label{compare}
Let $V_i$ consist of the $x\in L$ such that $ux\in A$ for some
$u\in A$ good at $i$. Then $A=\bigcap_i V_i$, and for every
$x\in L^\times$ either $x$ or $x^{-1}$ belongs to $V_i$.
\end{lemma}
\begin{proof}
Suppose $x\in V_i$ for each $i$, and choose $u_i$ good at $i$
with $u_i x\in A$. The element $u=\sum_i a_i u_i$ reduces at
each index to the chosen $u_i$ there. Thus $u$ is a unit of $A$
and $ux\in A$, giving $x\in A$. The reverse inclusion uses $u_i=1$.

\newpage
\noindent\emph{The intersection of two polynomial rings.}
To compare $x$ and $1$, it would be enough to find $u,v\in A$
such that
\[
             ux\in A,\qquad v x^{-1}\in A,\qquad u+v\in A^\times .
\]
Then at every index at least one of $u,v$ is good. The first
clears $x$ and the second clears $x^{-1}$. The choice may vary
with the index.

How can we certify that the four elements are integral? A polynomial
in $x$ need not be integral. But if it can also be written as a
polynomial in $x^{-1}$, the two expressions control opposite ends
of a finite list of powers. In fact
\[
                         B[x]\cap B[x^{-1}]\subseteq A .
\]
To see this, take
\[
    y=\sum_{i=0}^r p_i x^i=\sum_{j=0}^s q_j x^{-j},\qquad p_i,q_j\in B.
\]
Let $D$ be the $B$-span of $1,x,\ldots,x^{r+s}$. For $0\le k\le s$
the first expression for $y x^k$ uses powers between $k$ and $k+r$.
For $s\le k\le r+s$ the second uses powers between $k-s$ and $k$.
Thus $yD\subseteq D$. Since $1\in D$, the adjugate argument of
Section~\ref{sec:integers} gives a monic equation over $B$. The list
of powers need not be independent.

\smallskip
\noindent\emph{Cutting a dependence at a unit coefficient.}
Take a nonzero rational relation among $1,x,\ldots,x^n$. Divide
by a nonzero coefficient of least $\ell$-adic valuation. We get
$\sum_k c_kx^k=0$ with $c_k\in B$ and $c_j=1$ at the chosen index.
Multiply by $x^{-j}$ and include the middle term in both halves,
\[
 \begin{aligned}
 u&=\sum_{k\ge j}c_k x^{k-j}=-\sum_{k<j}c_k x^{k-j},\\
 v&=\sum_{k\le j}c_k x^{k-j}=-\sum_{k>j}c_k x^{k-j}.
 \end{aligned}
\]
The two halves add to $c_j=1$. Both belong to the intersection
just considered. The strict inequalities on the right leave room
for one further multiplication,
\[
 xu=-\sum_{k<j}c_k x^{k-j+1},\qquad
 x^{-1}v=-\sum_{k>j}c_k x^{k-j-1}.
\]
The exponents in the first sum are still nonpositive and those in
the second are still nonnegative. The original sums for $u$ and
$v$ give the opposite descriptions after multiplication. This proves
all four integrality assertions and completes the comparison.
\end{proof}

\paragraph{One cut written out.}
For instance, take $c_0+c_1x+x^2+c_3x^3=0$ with $c_i\in B$ and
cut at $x^2$. The two clearers are
\[
 u=1+c_3x=-c_1x^{-1}-c_0x^{-2},\qquad
 v=1+c_1x^{-1}+c_0x^{-2}=-c_3x.
\]
We can read off $xu=-c_1-c_0x^{-1}$ and $x^{-1}v=-c_3$.
Checking which of $u$ and $v$ survives in $k_i$ now decides
which of the two quotients we can form there.

In particular the proof supplies an actual denominator at each
index. We have used only a linear dependence and tests in $S$.

\newpage
\section{Uniformisers and ramification}\label{sec:ram}

Call $y\in A$ isolated at $i$ if it is nonzero and vanishes in
$k_i$ alone. Two such elements are comparable for divisibility in
$A$. Apply Lemma~\ref{compare} to their quotient at $i$, and use that both
are good at all other indices. The one of smaller $H$ divides the
other, and equality of heights gives associates.

\paragraph{How long must we search?}
An isolated element with least positive $H$ among all isolated
elements would do the job for isolated inputs. The difficulty with
this prescription is to know when to stop. If we could ensure that
our candidate divides $\ell$, it would suffice to test one element
in each residue class modulo $\ell A$. To ensure that divisibility
we add just two more elements to the list.

\begin{lemma}\label{uniformiser}
One can find an isolated $\pi_i$ which divides every element of
$A$ vanishing in $k_i$.
\end{lemma}
\begin{proof}
Use the $|S|=\ell^n$ representatives with integral coordinates
between $0$ and $\ell-1$. Recall that $a_i$ reduces to $1$ at $i$
and to $0$ at the other indices. Put $s_i=1-a_i$, replacing $s_i$
by $\ell$ if $1-a_i=0$. This last case can occur only when there
is a single index. Add
\[
                            s_i,\qquad s_i+\ell
\]
to the list. The first is isolated at $i$. The second has the same
residues, so is isolated there or is zero.

Discard zero and the entries which are not isolated at $i$. In
this nonempty finite list choose $\pi_i$ of least $H$. By the
comparison just proved, $\pi_i$ divides every retained entry.
In particular it divides $s_i$ and $s_i+\ell$, even if the second
is zero. Subtracting gives the desired information
\[
                              \pi_i\mid\ell .
\]
Now let $y$ be any isolated element at $i$. Its representative
$r$ modulo $\ell A$ has exactly the same images in the $k_j$.
Thus $r$ was retained or is zero. In $y=r+\ell z$ both summands
are divisible by $\pi_i$. This explains why the list exhausts all
possibilities for isolated inputs.

Finally suppose only that $x$ vanishes at $i$. It might vanish
elsewhere too. To remove the extra zeros form
\[
                           y=a_i x+s_i\pi_i .
\]
At $i$ the image of $y$ is zero, while at $j\ne i$ it equals the
nonzero image of $\pi_i$. Thus $y$ is isolated or zero. Subtract
$s_i\pi_i$ to see that $\pi_i$ divides $a_i x$. Consequently
$x/\pi_i\in V_i$, with clearer $a_i$. At all other indices $\pi_i$
itself is good. Lemma~\ref{compare} gives $x/\pi_i\in A$.
\end{proof}

\paragraph{What has been computed?}
We now have a generator of each kernel of $A\to k_i$. For
example, when $\ell$ has just one index, $\ell$ is already an
isolated element. It need not generate the kernel. A nonzero
nonunit in $A/\ell A$ may lift to an element with smaller $H$.
This is the reason for testing the full table even in this case.
The bound $\ell^n+2$ on the number of candidates is available
before any of their norms are calculated.

\newpage
\noindent\emph{Reading the exponents.}
We call $\pi_i$ a uniformiser at $i$. For a nonzero element of $A$,
divide by $\pi_i$ while possible. Each division decreases $H$ since
$\pi_i$ is a nonunit. Division at $i$ preserves goodness at every
other index. We have thus factored every $x\ne0$ in $A$ as a unit
times $\prod_i\pi_i^{w_i(x)}$. The exponents are unique by cancellation
and reduction in each $k_i$. They add on products and extend by
subtraction to $L^\times$. In particular
\[
 x\in A\ \Longleftrightarrow\ (\forall i)\ w_i(x)\ge0,\qquad
 v_\ell(Nx)=\sum_i H(\pi_i)w_i(x).
\]
Here and below valuation inequalities include zero with value $+\infty$.
Taking out a common power of $\pi_i$ after clearing denominators
gives $w_i(x+y)\ge\min(w_i(x),w_i(y))$. For $x\ne0$ we also have
$x\in V_i$ exactly when $w_i(x)\ge0$. Indeed one can clear negative
exponents at the other places by multiplying by the corresponding
powers of their uniformisers. Reduction in $k_i$ therefore extends
to $V_i$ by inverting the image of a denominator good at $i$.

Conjugation permutes these indices, called places over $\ell$, since
it permutes the simple kernels. It acts transitively. Indeed
$N(\pi_i)$ vanishes at $i$, hence at every index since it is rational,
and its factors vanish only along the orbit of $i$. Write $g$ for
the number of places. The values $e=w_i(\ell)$, $f=H(\pi_i)$ and
$q=|k_i|$ are independent of $i$, by conjugation. Thus
\[
                 n=gef,\qquad \ell^n=q^{ge},\qquad q=\ell^f.
\]
For the middle equality, factor $\ell$ in $A$ and divide successively
by its $ge$ factors. Each division has $q$ possible remainders since
$A/\pi_i A=k_i$, and cancellation gives uniqueness of the digits.

Here are the possible answers, since $n$ is prime.
\[
\begin{array}{c|ccc|c}
 &g&e&f&v_\ell(Nx)\\ \hline
 \text{split}& n&1&1&\sum_i w_i(x)\\
 \text{inert}&1&1&n&n w_1(x)\\
 \text{ramified}&1&n&1&w_1(x)
\end{array}
\]
In the inert case the residue field has degree $n$ over $\F_\ell$.
In the ramified case there is one place and conjugation fixes its residue field
$\F_\ell$. Hence $\ell$ divides the nonzero integer $N(\sigma a-a)$.
Factoring its absolute value by trial division and testing the finite
rings gives the complete list of ramified primes. For a given
target $b$ we also run the calculation at each prime in $b$.
At this point we know exactly where the exponents of $b$ might
exclude a norm and where ramification can impose a further test.

\paragraph{Separating the local factors.}

We can now separate the places in the local equation. For $k>0$,
\[
    \OO/\ell^k\OO \simeq A/\ell^k A
         \simeq \prod_i A/\pi_i^{ek}A .
\]
The first isomorphism uses inversion of denominators prime to $\ell$.
For the second, the ideals $\pi_i A$ are distinct maximal ideals.
Their powers are still pairwise comaximal, by expanding
$1=(u+v)^{2ek-1}$ with $u,v$ in two respective ideals.
For comaximal ideals $I,J$ with $u+v=1$, the element $xv+yu$
has residues $x,y$ and $I\cap J=IJ$ by the same identity.
Iteration proves the formula. Thus compatible rows give one completed
factor per place, and the determinant norm multiplies their norms.

\newpage
\section{Divisors and a small unit construction}\label{sec:boxes}

Suppose we want $N(x)=b$. By Section~\ref{sec:ram} the unknown
exponents $d_P=w_P(x)$ must satisfy
\[
        f_\ell\sum_{P\mid\ell}d_P=v_\ell(b)\qquad
        \text{at each rational prime }\ell .
\]
We can solve these equations in integers exactly when
\begin{equation}\label{mass}
                   f_\ell\mid v_\ell(b)\quad\text{for all }\ell .
\end{equation}
Indeed put $v_\ell(b)/f_\ell$ at one place above $\ell$ and zero
at the others. At a split prime we may redistribute this sum freely.
The difficulty is to realise all the exponents simultaneously by one $x$.

A \emph{divisor} $D=\sum_P d_P P$ is a finite integer combination
of places. It is effective if all $d_P\ge0$. We call its norm $m(D)$
its \emph{mass}. The definitions are
\[
 m(D)=\prod_P q_P^{d_P},\qquad \divi x=\sum_P w_P(x)P \quad(x\ne0).
\]
We call $D$ \emph{principal} if $D=\divi x$ and call $x$ a generator.
Since $q_P=\ell^{f_\ell}$ for $P\mid\ell$, the equations above say
precisely that $m(D)=|b|$. In particular $m(\divi x)=|N(x)|$.
We can change the sign of the norm by replacing $x$ by $-x$.

The coefficient $d_P$ records the number of digits to be set equal
to zero at $P$ when we require $\divi x\ge D$ for an effective $D$.
For integral $x\ne0$ only primes dividing $N(x)$ can occur. Clearing
denominators deals with arbitrary $x$. Thus $\divi x$ has finite support.
It is effective precisely when
$x\in\OO$, by testing the denominators of the coordinates on $b_i$.
Only finitely many effective divisors have mass at most a given
bound, and they can be listed since $q_P\ge\ell$ for $P$ over $\ell$.

Choose an integer $B>1$ greater than every $\sum_i|\sigma^j b_i|$
in the chosen real embedding. Write $C=B^n$.
\begin{lemma}\label{boxes}
For every effective $D$ there is an $x\ne0$ with
$\divi x=D+E$, where $E$ is effective and $m(E)\le C$.
\end{lemma}
\begin{proof}
Choose $m^n\le m(D)<(m+1)^n$. Label the $(m+1)^n$ elements
$\sum u_i b_i$, $0\le u_i\le m$, by their residues modulo
$\pi_P^{d_P}$ in the respective local rings. There are at most
$m(D)$ labels by successive division. The difference $x$ of two
distinct elements with equal labels has $\divi x\ge D$ and each
$|\sigma^j x|<Bm$. Hence $|N(x)|\le C m(D)$.
\end{proof}

Write any divisor as $D_1-D_2$ with both $D_i$ effective.
Apply the lemma first to $D_1$ and then to $D_2+E$, obtaining
$\divi x=D_1+E$ and $\divi y=D_2+E+E'$. Thus
$D_1-D_2=\divi(x/y)+E'$ with $m(E')\le C$.

\begin{lemma}\label{oneunit}
There is a unit $\eta\in\OO^\times$ of norm $1$ with
$\eta>1$ and $0<\sigma^j\eta<1$ for $1\le j<n$.
\end{lemma}
\begin{proof}
For an integer $Q\ge1$ put $m=(BQ)^{n-1}$. In the preceding box,
each of the last $n-1$ real coordinates ranges over an interval of
length $<Bm$. Starting at its minimum, use $BQm$ half-open intervals
of length $1/Q$. Endpoints are comparable in our ordered field.
There are at most $(BQm)^{n-1}=m^n$ labels. A collision gives
$0\ne x\in\OO$ with $|x|<Bm$ and $|\sigma^j x|<1/Q$ for $j>0$.
Consequently $1\le|N(x)|\le C$, so each of the last coordinates
has absolute value $>1/(Bm)$.

Replace $Q$ by $Bm$ and repeat. Each of the last absolute values
strictly decreases. Two divisors must agree after at most one more
step than the number of effective divisors of mass at most $C$.
The later element divided by the earlier is a unit. Its square has
the required properties by the product formula for the norm.
\end{proof}

\newpage
\section{Divisor classes and units}\label{sec:classes}

For a first reading, keep in mind the difference between prescribing
the exponents of $b$ and prescribing those of a possible solution.
At a split prime the former determines only the sum of the latter.
Even after we allow all distributions of this sum, there can still
be a reason why no solution exists.

\paragraph{A first obstruction modulo seven.}\label{ex:seven}
Take
\[
        F=X^3-6X^2-9X-1,\qquad \theta=X^2-7X-2 .
\]
The rational root test leaves only $\pm1$, and neither is a root.
The cubic is therefore irreducible. Reduction modulo $F$ gives
$F(\theta)\equiv0$ and $\theta(\theta(X))\equiv8+6X-X^2$.
Multiplying the three conjugate differences gives
$N(\sigma\alpha-\alpha)=63$. We have
\[
 \begin{aligned}
   F(X+1)&=X^3-3X^2-18X-15, & N(\alpha-1)&=15,\\
   F(X+2)&=X^3-21X-35,      & N(\alpha-2)&=35 .
 \end{aligned}
\]
At every place above $3$ the first equation gives $\alpha=1$ in
the residue field. Thus every such place contributes at least one
to $v_3(N(\alpha-1))=1$. There is just one place and its residue
degree is one, so $3$ ramifies. The second equation gives the same
conclusion at $7$. These exhaust the prime divisors of $63$.

Consider $b=5$. The equality $v_5(N(\alpha-1))=1$ forces $f_5=1$.
Thus $5$ passes \eqref{mass}. Suppose $N(x)=5$. At the unique
place over $7$ we would have $w_P(x)=0$. All three conjugates
have the same nonzero residue there, giving
\[
                         5=\overline{x}^{\,3}\quad\text{in }\F_7 .
\]
This is impossible, since the nonzero cubes are $1,-1$. The argument
also excludes solutions with denominators, because $w_P(x)=0$
allows reduction in the ring $V_i$ belonging to $P$.

\paragraph{Five questions.}
The following groups keep track of the choices in this example
and in the general problem. We write $J$ additively even though
its signed masses multiply.
\begin{center}
\begin{tabular}{@{}c@{\quad}p{0.87\linewidth}@{}}
$J$ & Can we distribute the exponents of $b$ among the places above
each prime and record its sign? \\[3pt]
$\mathcal C$ & For this particular distribution, can one element
realise all the exponents and the sign? \\[3pt]
$\mathcal A$ & Can we do so after redistributing exponents among
conjugate places? \\[3pt]
$W$ & Which answers do the residue tests give? \\[3pt]
$G$ & Does every possible tuple of answers occur for a number
passing the exponent test?
\end{tabular}
\end{center}
The last question will allow us to answer the third. We shall
count the classes in $\mathcal A$ and find exactly as many as
there are tuples in $W$. Every tuple must occur if these tests
are to distinguish the classes.

\newpage
\noindent\emph{Testing one distribution.}
Write $\eta_i$ for the conjugate of $\eta$ expanding at embedding $i$.
The $\eta_i$ are cyclically permuted and $\prod_i\eta_i=1$.
Fix an integer $b_0>\eta$ and put $\rho(x)=\max_i|\sigma^i x|$.
For any bound on $\rho(x)$ there is a finite list of all integral
$x$ satisfying it. Indeed the inverse embedding matrix bounds their
integer coordinates by its maximum absolute row sum times the bound.

If $\rho(x)>b_0+|N(x)|$ for nonzero integral $x$, some absolute
coordinate is $<1$. Multiply by the $\eta_i$ expanding there.
That coordinate remains below $b_0$ and all the others decrease.
The maximum strictly decreases in a finite list. Thus, to decide
whether an effective divisor $D$ has a generator of specified norm
sign, search up to $\rho(x)\le b_0+m(D)$. The reduction following
Lemma~\ref{boxes} extends the decision to all divisors, adjusting
the sign by that of $N(x/y)$.

To keep track of $b$ itself, attach a sign $\varepsilon$ to $D$.
In the group $J$ of these pairs we add divisors and multiply signs.
Define the \emph{signed mass} and the \emph{principal pair} of $x$ by
\[
  \nu(D,\varepsilon)=\varepsilon m(D),\qquad
  \PP(x)=(\divi x,\sgn N(x)).
\]
Adding $\PP(x)$ to a pair multiplies its signed mass by $N(x)$.
We say that two pairs $j,j'$ represent the same \emph{divisor class} if
$j-j'=\PP(x)$ for some $x$. Then $\nu(j)/\nu(j')=N(x)$.
The group $\mathcal C=J/\PP(L^\times)$ of these classes is finite.
Indeed every class has a representative with effective divisor of
mass at most $C$ by Lemma~\ref{boxes} and its application above.
The search for a generator decides equality of classes. The sign
does not affect the class since $\PP(-1)=(0,-1)$.

There is a second way to change $j$. Conjugation permutes the
places above each $\ell$ and leaves the sign alone. Subtracting
one from the exponent at $P$ and adding one at $\sigma P$ amounts
to adding $(\sigma P-P,+1)$ to $j$. This preserves the signed mass
since $q_P=q_{\sigma P}$. Write $\delta j=\sigma j-j$.
Thus $\nu(\delta j)=1$ and $\delta$ acts on classes since
$\delta\PP(x)=\PP(\delta x)$, where $\delta x=\sigma(x)/x$.

Two generators of a principal pair differ by an element of
$U=\ker\PP$, the group of norm-one units. We need the following
count to allow for this freedom in choosing a generator.

\begin{lemma}\label{unitindex}
The quotient $U/\delta U$ has order $n$.
\end{lemma}
\begin{proof}
Let $U_0$ be generated by the $\eta_i$. Their only relation is
generated by $\prod_i\eta_i=1$. Indeed, subtract the least exponent
from all exponents. A nonempty remaining product contracts at the
omitted coordinate. Thus $U_0/\delta U_0$ has order $n$, since all
generators become equal and the sum of exponents modulo $n$ is
well defined.

The group $U/U_0$ is finite by the preceding reduction. Here is an
equality test. To bring $x\in U$ to $1$, repeatedly choose the first
absolute coordinate below $1$ and multiply by the corresponding
$\eta_i$. Any successful word can be written with nonnegative
exponents and must use that generator, which may be moved to the
front. Hence the length of a shortest successful word decreases.
If no coordinate is below $1$, all have absolute value $1$, and
$x=1$ since $-1$ has norm $-1$. The search stays within the initial
bound enlarged to $b_0$, so a repetition certifies failure.

For clarity, these tests give representatives even modulo
$\delta U_0$. Choose one $v$ per coset of $U_0$ in $U$. Write a
given unit as $v$ times a word in the $\eta_i$ by the search just
described. Modulo $\delta U_0$ only the length of that word modulo
$n$ matters. Thus each $v$ gives precisely $n$ representatives.

Finally $\delta$ induces a bijection $U/U_0\to\delta U/\delta U_0$,
since the only fixed norm-one unit is $1$. Compute $[U:\delta U_0]$
through $U_0$ and through $\delta U$ and cancel $[U:U_0]$.
\end{proof}

\newpage
\section{Comparing two rational numbers up to norms}\label{sec:obstructions}

Suppose $b$ satisfies \eqref{mass}. Choose a pair $j_b$ of signed
mass $b$. Any other choice differs by an element of $\delta J$.
Indeed the signs agree, and above each $\ell$ the differences of
exponents sum to zero. Fix one place $P$ above $\ell$. The
difference of the two divisors above $\ell$ is then a sum of
integer multiples of $\sigma^i P-P$, and
\[
       \sigma^i P-P=\sum_{k=0}^{i-1}(\sigma^{k+1}P-\sigma^kP).
\]
Each summand moves one unit of the exponent along the cycle.

We therefore allow both changes of Section~\ref{sec:classes}. First pass to
divisor classes, then identify classes differing by $\sigma a-a$
for any $a\in\mathcal C$. The resulting group is
$\mathcal A=\mathcal C/\delta\mathcal C$. For $b,c$ satisfying
\eqref{mass} we have
\[
     [j_b]=[j_c]\ \text{in }\mathcal A
     \quad\Longleftrightarrow\quad b/c=N(w)\ \text{for some }w\in L^\times .
\]
Indeed equality means $j_b-j_c=\PP(w)+\delta j'$ for some $w,j'$.
Take signed masses. Conversely, if $b/c=N(w)$ then $j_b-\PP(w)$
and $j_c$ have the same signed mass. In particular $b$ is a norm
exactly when $[j_b]=0$. In that case run through representatives
$j'$ of the finite group $\mathcal C$ until the generator test
gives $j_b-\delta j'=\PP(w)$. This produces the required $w$.

\paragraph{Why count fixed classes?}
We know how to compute $\mathcal A$ for one field, but still need
a formula for its size. For an endomorphism $d$ of a finite group
written additively, each nonempty fibre is a translate of the
kernel. Thus the index of the image is the size of the kernel.
Here $d=\delta$, so we must count the classes fixed by $\sigma$.

A class can be fixed even though its representative $j$ moves.
In this case $\sigma j-j=\PP(x)$ for some $x$. To make the
representative fixed, we want to replace $j$ by $j-\PP(z)$.
That will work if
\[
                      \frac{\sigma(z)}{z}=x .
\]
Multiplying the conjugates shows that $N(x)=1$ is necessary.
It holds here because $\nu(\sigma j)=\nu(j)$. The converse is
Hilbert's theorem~90. We give its short linear algebra proof.
Abel~\cite[\S\,3, p.~140, formulas (28)--(30)]{Abel} already uses
the special sum obtained below for $x=\zeta^{-1}$, $\zeta^n=1$,
after extending scalars to $\Q(\zeta)$ and letting $\sigma$ fix $\zeta$.
Shifting the index gives
\[
 R=\sum_{i=0}^{n-1}\zeta^i\sigma^i(\alpha),\qquad
 \sigma(R)=\zeta^{-1}R .
\]
\begin{lemma}\label{hilbert}
If $N(x)=1$, one can find $z\in L^\times$ with $x=\delta z$.
\end{lemma}
\begin{proof}
Put $T(y)=\sigma(y)/x$. Then $T^n=1$, so $S=1+T+\cdots+T^{n-1}$
has image fixed by $T$. It cannot vanish on $1,\alpha,\ldots,\alpha^{n-1}$.
Indeed $S$ is a linear combination over $L$ of the $\sigma^i$ with
first coefficient $1$, and the matrix of evaluations is invertible.
Take any nonzero value $z$ of $S$ on this list. Then $T(z)=z$,
which is the required equation. In particular at most $n$ evaluations
are needed to change the representative.
\end{proof}

\newpage
\noindent\emph{Fixed pairs and fixed classes.}
A superscript $\sigma$ denotes the subgroup of fixed elements.
A rational number gives a fixed principal pair. The converse
can fail, and we must count exactly how many times it fails.

\begin{proposition}\label{classcount}
If $s$ rational primes ramify, then $n\,|\mathcal A|=n^s$. In particular $s\ge1$.
\end{proposition}
\begin{proof}
As explained above,
$|\mathcal A|=[\mathcal C:\delta\mathcal C]=|\mathcal C^\sigma|$.
The distinction between two equations is important here,
\[
 \begin{array}{ll}
 \sigma j=j &\text{for a fixed pair},\\
 \sigma j=j+\PP(x)\text{ for some }x &\text{for a representative of a fixed class}.
 \end{array}
\]
We will count the domain and the fibres of the map
\[
  \rho:J^\sigma/\PP(\Q^\times)\longrightarrow\mathcal C^\sigma,
               \qquad j\bmod\PP(\Q^\times)\longmapsto [j].
\]

\smallskip
\noindent\emph{Counting the domain.}
In a fixed divisor the exponent is constant on the places above
each $\ell$. Adding $\divi\ell$ increases this common exponent
by $e_\ell$ and changes no other exponent. All rational principal
pairs are obtained from these and $\PP(-1)=(0,-1)$ by addition
and subtraction. We may therefore take positive sign and reduce
each exponent modulo $e_\ell$, independently. Only the $s$ ramified
primes contribute, with $n$ choices each. The domain has order $n^s$.

\smallskip
\noindent\emph{Obtaining every fixed class.}
Take a representative $j$ of a fixed class, find $x$ with
$\delta j=\PP(x)$, and use Lemma~\ref{hilbert} as above to find
$z$ with $\delta z=x$. Now $\delta(j-\PP(z))=0$. This gives
a preimage under $\rho$.

\smallskip
\noindent\emph{Measuring the ambiguity.}
An element of the kernel is represented by a fixed pair which
is principal, say $\PP(y)$. The pair is fixed precisely when
\[
            0=\delta\PP(y)=\PP(\sigma(y)/y),
             \qquad\text{that is,}\qquad \delta y\in U .
\]
A generator of the same pair is $yu$ with $u\in U$. Its quotient
under conjugation is $(\delta y)(\delta u)$. Changing the pair by
$\PP(q)$ for $q\in\Q^\times$ multiplies the generator by $q$ and
leaves this quotient unchanged. Hence the rule
\[
  \ker\rho\longrightarrow U/\delta U,\qquad
           \PP(y)\bmod\PP(\Q^\times)\longmapsto\delta y\bmod\delta U
\]
is well defined and multiplicative in the generators. If the answer
is trivial, $\delta y=\delta u$ for some $u\in U$. Then $y/u$ is
fixed, hence rational, so $\PP(y)=\PP(y/u)$ represents zero.
Conversely given $u\in U$, its norm is one. Lemma~\ref{hilbert}
finds $y$ with $\delta y=u$, and the displayed calculation shows
that $\PP(y)$ is fixed. This proves bijectivity.

By Lemma~\ref{unitindex} each fibre of $\rho$ therefore has $n$
elements. Counting the domain by its fibres gives
\[
           n^s=n\,|\mathcal C^\sigma|=n\,|\mathcal A|.\qedhere
\]
\end{proof}

\paragraph{Returning to the cubic.}
The fixed pairs modulo rational pairs have one exponent modulo
three over $3$ and one over $7$. This gives nine possibilities.
The kernel just computed identifies them in groups of three,
leaving three fixed classes in $\mathcal C$. By the fibre count
there are therefore three classes in $\mathcal A$ too. So a single test with three
answers could distinguish all the possibilities. The calculation
modulo seven on page~\pageref{ex:seven} suggests which test to try.

\newpage
\section{The residue tests}\label{sec:tests}

There are $n^{s-1}$ classes to distinguish. We shall use $s-1$ tests,
each with $n$ possible answers. Omit one ramified prime $\ell_0$,
choosing $n$ if it ramifies. Let $S$ consist of the remaining
ramified primes and put
\[
           M=\prod_{\ell\in S}\ell,\qquad
           W_\ell=\F_\ell^\times/(\F_\ell^\times)^n,\qquad
           W=\prod_{\ell\in S} W_\ell .
\]
An empty product gives $M=1$ and the trivial group. Two nonzero
residues give the same answer in $W_\ell$ exactly when their quotient
is an $n$-th power. For instance, for $n=3$ and $\ell=7$ this means
that they agree up to sign, as on page~\pageref{ex:seven}.

When $v_\ell(b)=0$ we simply use the residue of $b$. Otherwise
we first divide out a norm to bring the exponent to zero.
Indeed, for the unique place $P$ over $\ell$, put $\pi=\pi_P$ and
$\lambda=N(\pi)$. Then $v_\ell(\lambda)=1$. Thus in both cases put
\[
       t_\ell(b)=\bigl[\overline{b\lambda^{-v_\ell(b)}}\bigr]
                     \ \in W_\ell ,
\]
where the bar reduces a unit modulo $\ell$. This is multiplicative.
It gives $1$ on norms, since $x/\pi^{w_P(x)}$ is a local unit and its
$n$ conjugates have the same residue. Their product reduces to
an $n$-th power.

\begin{lemma}
For every $\ell\in S$, the group $W_\ell$ has order $n$.
\end{lemma}
\begin{proof}
Put $z=\sigma a-a\ne0$ and let $\xi$ be the residue of the unit
$\sigma z/z$. The residues of $\sigma^j z/z$ are $\xi^j$, by
telescoping and the trivial residue action. Hence $\xi^n=1$.
Also $\sum_{j=0}^{n-1}\xi^j=0$ since $\Tr(z)=0$. If $\xi=1$ we
would have $\ell\mid n$, excluded by our choice of omitted prime.
Thus the $n$ powers of $\xi$ are distinct. They exhaust the roots
of $X^n-1$ by the degree bound. Every nonempty fibre of the
$n$-th power map therefore has size $n$.
\end{proof}

Adding $\PP(x)$ multiplies the signed mass by a norm and adding
$\delta j'$ leaves it unchanged. Thus the answers $t=(t_\ell)_{\ell\in S}$
give a well-defined homomorphism
\[
        \psi:\mathcal A\longrightarrow W,\qquad [j]\longmapsto t(\nu(j)).
\]
Both groups have order $n^{s-1}$. To show that the tests distinguish
the classes it therefore suffices to show that every tuple of answers
occurs for some signed mass. This is the main step of the proof.

Put $G=W/\operatorname{im}\psi$ and $h=|G|$. Thus $h=1$ is our goal.
Write $[d]\in G$ for the
label of an integer $d$ prime to $M$, obtained from its residues.
The label map from $\prod_{\ell\in S}\F_\ell^\times$ is onto $G$
by definition. Every tuple is represented by a positive integer
prime to $M$, by the Chinese remainder construction. For each
$\ell$, multiply $M/\ell$ by its inverse modulo $\ell$ and combine
these selectors with the prescribed residues.

The crucial property is that for every place $P$ above a prime
$r\nmid M$ we have
\begin{equation}\label{label}
                         [q_P]=1.
\end{equation}
Indeed $q_P$ is the signed mass of $(P,+1)$. We prove that
\eqref{label} forces $h=1$. The argument uses a finite ring table
on which taking the $q_P$-th power acts by this very label.

For the example on page~\pageref{ex:seven}, the signed masses $1,5,25$
are available and give the three answers up to sign modulo $7$.
Here $G$ is visibly trivial. We need a way to prove the same result
uniformly, without guessing suitable primes such as $5$.

\newpage
\subsection*{How could one rule out a missing answer?}\label{sec:plan}

All the groups above can be listed. In particular we know the
integer $h$, so we can branch on $h=1$ or $h>1$. In the second
case choose two distinct labels $a,b\in G$. We will use them to
try to do the construction of Lemma~\ref{boxes} twice at once.

Recall what made that lemma work. To enforce $D\le\divi x$
we labelled points of a box by $m(D)$ possible lists of digits.
A collision gave $x$ with $|N(x)|\le C m(D)$. Hence the extra
divisor $\divi x-D$ belonged to a fixed finite list. From $x$
and the extra divisor we could recover $D$.

Suppose we want to record a pair $D_1,D_2$ with
$m(D_1)m(D_2)\le X$. Applying the lemma twice would give two
elements of independently varying sizes. Using the single divisor
$D_1+D_2$ loses the way in which its exponents were divided up.
Instead we look for two ways of reading digits from the same
short vector, with control of the \emph{product} of the two masses.
\begin{center}
\begin{tabular}{@{}p{0.41\linewidth}@{\quad}p{0.50\linewidth}@{}}
\hline
Lemma~\ref{boxes} & Proposition~\ref{onto} \\ \hline
One divisor $D$ & Two divisors $D_1,D_2$ \\
A box in $\OO$ & A box in $\OO\otimes_\Z\mathcal B$ \\
Zero digits for $x$ & Zero digits for two translates of $x$ \\
A small difference by pigeonhole & A small difference by pigeonhole \\
One bounded complement & Two bounded complements \\ \hline
\end{tabular}
\end{center}

What should the multiplication table $\mathcal B$ do? We want
a translation $\tau_g$ for every label $g$. Their product on any
nonzero vector should give a nonzero scalar
\[
                        z(x)=\prod_{g\in G}\tau_g x\in\OO .
\]
This will control the extra digits of the two selected factors
(Lemma~\ref{nonzero}). At each place $P$ away from $M$ we also
need a way of reading one scalar coordinate of the whole table
which preserves products (Lemma~\ref{coord}). We can then read
that coordinate on $\tau_a x$ and on $\tau_b x$ to any required
precision, even when both divisors involve $P$.

More precisely, if $\lambda_P$ reads a scalar to precision $H$,
we will prescribe the first $d_{1,P}$ digits of $\lambda_P(\tau_a x)$
and the first $d_{2,P}$ digits of $\lambda_P(\tau_b x)$, where
$D_i=\sum_P d_{i,P}P$. The number of possible lists is at most
\[
          \prod_P q_P^{d_{1,P}+d_{2,P}}=m(D_1)m(D_2).
\]
We do not have to solve for given digits. Two points of the box
with the same list give all the required zeros by subtraction.
Even if the two readings happen to be equal, the scalar product
has two separate factors.

With these two properties, at most a constant times $X$ pairs
could be recorded. Yet the same boxes in $\OO$ that gave us
the upper bound for single divisors give too many pairs, by
varying the share of the size bound assigned to the first divisor.

The next page is an optional comparison with an analytic proof.
The finite construction continues in Section~\ref{sec:periods} on
page~\pageref{sec:periods}.

\newpage
\subsection*{From a pole of a zeta function to a finite count}
\label{sec:comparison}

Why should \eqref{label} force $G$ to be trivial? We first explain
an analytic proof for comparison. The proof starting in
Section~\ref{sec:periods} uses only the definitions and results
preceding this comparison.

\paragraph{What complete splitting would imply.}
In the usual cyclotomic description, the quotient
$(\Z/M\Z)^\times\to G$ cuts out a subfield $K$ of $\Q(\zeta_M)$
with Galois group $G$. The omitted prime $\ell_0$ ramifies in $L$
and is unramified in $K$ since $\ell_0\nmid M$. As $[L:\Q]$ is
prime, $K\cap L=\Q$. Hence $E=LK$ has degree $h$ over $L$.
At a place $P$ of $L$ away from $M$, Frobenius acts on $\zeta_M$
by raising it to the power $q_P$. Its restriction to $K$ is
therefore $[q_P]$ (compare \cite[V, Example~3.2]{Milne}).
By \eqref{label} every such $P$ splits completely in $E$.

Write $\zeta_F^{(M)}$ for the Dedekind zeta function of a number
field $F$ with the factors above $M$ removed. Each $P$ now gives
$h$ factors of the same norm in $E$. Thus for real $t>1$,
\[
  \zeta_E^{(M)}(t)
     =\prod_{P\nmid M}(1-q_P^{-t})^{-h}
     =\bigl(\zeta_L^{(M)}(t)\bigr)^h .
\]
Each zeta function has a simple pole at $1$
\cite[VI, Corollary~2.12]{Milne}. Removing finitely many factors
preserves the order of the pole. The two sides have pole orders $1$
and $h$, so $h=1$. This is the case of the splitting-density
argument that concerns us~\cite[VI, Theorem~3.4]{Milne}.

\paragraph{Why pairs suffice.}
The square of $\zeta_L^{(M)}$ counts ordered pairs of effective
divisors away from $M$. The coefficient of $a^{-t}$ counts exactly
those with $m(D_1)m(D_2)=a$. If $h\ge2$, two of the $h$ factors
already account for every such pair, by taking zero divisors in
the other positions. This suggests counting just these pairs.

Let $A(X)$ be their number for $m(D_1)m(D_2)\le X$.
Section~\ref{sec:pairs} proves, for explicit positive integers
$c,m_0$ and $b_*=2^n$, that
\[
 h\ge2\ \Longrightarrow\ A(X)\le cX,\qquad
 A(m_0^2 b_*^u)\ge (u+1)b_*^u \quad (u\ge0).
\]
The factor $u+1$ counts the ways to distribute $u$ between two
levels of boxes. To see the extra logarithm explicitly, write
$X=m_0^2 b_*^u$. The lower bound becomes
\[
       A(X)\ \ge\ \frac{X}{m_0^2}
          \left(1+\log_{b_*}\frac{X}{m_0^2}\right).
\]
The count itself needs only integers. Taking $u=c m_0^2$ gives the
contradiction in one finite calculation. The upper bound is the
essential step. We derive it from one residue coordinate at each
relevant place of $L$, without computing a single divisor of $E$.

\paragraph{Where does Chevalley's proof enter?}
One can already avoid density theorems by a different argument.
Chevalley deduces the existence of primes which do not split
from a lower bound for a norm index and approximation
\cite[\S13, Corollary~2 to Theorem~13.1]{Nagoya}.
In the notation of this page his argument could be applied to a
cyclic subextension of prime degree of $E/L$ if $h>1$.
Here we go directly from a missing residue answer to the bound
on pairs, using the table of periods. In Appendix~\ref{app:fields}
the connection with Chevalley is much closer. There the count
supplies primes in his method of proving the opposite inequality.
Section~\ref{nf:chevalley} compares the two arguments step by step.

\newpage
\section{A table of periods}\label{sec:periods}

We want to read a scalar at $P$ from each row of a multiplication
table. Every element $y$ of $k_P$ satisfies $y^{q_P}=y$. We will
make the same identity hold for every row modulo $P$, using the
equality $[q_P]=1$. Section~\ref{sec:coordinate} explains how that
identity lets us read a scalar. The number $q_P$ acts on a ring in
residue characteristic $r$ by the power map $y\mapsto y^{q_P}$.
On a formal root of unity this action is especially simple,
\[
                     (T^a)^{q_P}=T^{a q_P}.
\]
Thus taking powers multiplies indices. If the indices are residues
modulo $\ell$, we can arrange this just by imposing $T^\ell=1$.
To make the action depend only on a label, add the terms whose
indices have that label. These sums are called \emph{periods}.

\paragraph{Three periods modulo seven.}\label{period:seven}
First use all three classes of $\F_7^\times/\{\pm1\}$, before
passing to any quotient by attained answers. In
$\Z[T]/(1+T+\cdots+T^6)$ put
\[
 E_1=-T-T^6,\qquad E_2=-T^2-T^5,\qquad E_3=-T^3-T^4 .
\]
The minus signs give $E_1+E_2+E_3=1$. Since $T^7=1$,
\[
 \begin{aligned}
 E_1^2&=T^2+2+T^5=2-E_2,\\
 E_1E_2&=T^3+T^6+T+T^4=-E_1-E_3 .
 \end{aligned}
\]
Substitution $T\mapsto T^2$ cycles the three rows, so these two
products give the whole table. In characteristic two they give
\[
          E_1^2=E_2,\qquad E_2^2=E_3,\qquad E_3^2=E_1 .
\]
For example $E_1^8=E_1$ because $8$ has trivial label modulo $7$.
It is this agreement between raising to a power and multiplying
indices that we want. The example uses $W_7$ itself. For the cubic
field on page~\pageref{ex:seven} all answers occur, so its quotient
$G$ has just one element.

\paragraph{The general table.}
For $\ell\in S$ take the ring $\Z[T]/(1+T+\cdots+T^{\ell-1})$.
We have $T^\ell=1$. Write $e_a=-T^a$ for $a\bmod\ell$. The
$e_a$ with $a\ne0$ form a basis, since $T$ is invertible and the
usual basis starts with $1$. Thus
\[
 e_0=-\sum_{a\ne0}e_a,\qquad 1=-e_0,\qquad e_a e_b=-e_{a+b}.
\]
Take the tensor product of these tables over $\Z$, that is, take a
basis $e_{\mathbf a}$ indexed by tuples of nonzero residues and
multiply componentwise, expanding by the displayed rules. Each tuple
of units acts by multiplying the indices. These are ring automorphisms.

For $g\in G$ put $E_g=\sum_{[\mathbf a]=g}e_{\mathbf a}$, using the
label map of Section~\ref{sec:tests}. The span $\mathcal B$ of the
$E_g$ is a subring, since these are the orbit sums for the kernel
of the label map and a fixed vector is constant on each orbit.
Its unit is $\sum_g E_g$. Multiplication of indices by any tuple
of label $g$ induces the same translation $\tau_g(E_j)=E_{gj}$.
All these statements can be read on coefficient lists, also after
reduction, since the sums have disjoint nonempty supports.

\newpage
\noindent\emph{Powers in residue characteristic.}
For $r\nmid M$ prime and $q$ a positive power of $r$, we have
\begin{equation}\label{frob}
                     E_j^q=\tau_{[q]}E_j\quad\bmod r .
\end{equation}
Indeed the $r$-th power is additive in characteristic $r$, and
$(-T^a)^q=-T^{aq}$ there, also for $r=2$. In particular the
$r$-th power permutes the basis over $\F_r$. No nonzero element
can be nilpotent, since a sufficiently high iterated $r$-th power
would vanish. Over a field of $q$ elements the $q$-th power fixes
scalars, by multiplying all nonzero elements by a given nonzero
scalar and comparing products. Thus for $q=q_P$ as in
\eqref{label}, the $q$-th power fixes the entire algebra over $k_P$.

This supplies the starting point for the coordinate construction
in Section~\ref{sec:coordinate}. First we must prevent a different
failure. A multiplication table can have zero divisors. Were
$\prod_g\tau_g x$ zero for a nonzero $x$, a small box difference
could have arbitrarily many zero digits. No bound on the complements
would follow.

\begin{lemma}\label{nonzero}
For $0\ne x\in L\otimes_\Z\mathcal B$, the product
$z(x)=\prod_{g\in G}\tau_g x$ is a nonzero scalar in $L$.
\end{lemma}
\begin{proof}
Translation permutes the factors of $z(x)$, so the coefficients
of $z(x)$ on the $E_g$ are constant. Their common value times
$\sum_g E_g=1$ gives the scalar.
Here is how to check nonvanishing without knowing whether the
table is a field. For a multiplicative map $f$ of the table into
itself consider the property
\[
             u\ne0 \quad\Longrightarrow\quad u f(u)\ne0 .
\]
It is stable under composition. Indeed if $f,g$ have the property
and $u\ne0$, put $v=u f(u)$. Then
\[
          0\ne v g(v)=u f(u)g(u)g(f(u))
\]
has $u g(f(u))$ as a factor. Also $u\prod_i f_i(u)\ne0$ for any
finite list of maps with this property. To see the induction step,
take $v=u f_1(u)$. Then
\[
  0\ne v\prod_{i>1} f_i(v)
     =\Bigl(u\prod_{i\ge1} f_i(u)\Bigr)\prod_{i>1} f_i(f_1(u)).
\]
A zero factor would make the whole product zero.

We use this observation twice. First we pass from coefficients
in $L$ to coefficients in $\Q$ by multiplying conjugates. Then we
can use rational prime factorisation to reach every translation.

The action of $\sigma$ on coefficients has the property. At the
omitted prime $\ell_0$ divide by a nonzero coefficient of least valuation.
The normalised coefficients are integral there and one is $1$.
Since $\ell_0\nmid M$, the table has no nonzero nilpotents
modulo $\ell_0$. Since $\ell_0$ ramifies, conjugation fixes residues.
The normalised row reduces to a nonzero row, and its conjugate has
the same reduction. Their product reduces to a nonzero square by
\eqref{frob}. Undoing the scalar division preserves nonvanishing.
Thus $y=\prod_{i=0}^{n-1}\sigma^i x$ is a nonzero multiple of $x$
and has rational coefficients, since $\sigma$ permutes the factors.

For rational rows $\tau_{[r]}$ has the property for each prime
$r\nmid M$. Normalise at $r$ as above. The reduced product is now
the $(r+1)$-st power of a nonzero row by \eqref{frob}. Factor the
positive representatives of the labels into primes to obtain the
property for every $\tau_g$ by composition. Apply the list assertion
to all $g$ except the identity. Thus $\prod_g\tau_g y$ is nonzero.
Writing $y=xv$ shows that this last product is $z(x)z(v)$, so
$z(x)$ is nonzero as required.
\end{proof}

\newpage
\section{One coordinate at each place}\label{sec:coordinate}

Write $\Lambda=\OO\otimes_\Z\mathcal B$ and $D=nh$. Its integral
basis consists of the $b_i E_g$. If $x\ne0$ has integer coordinates
of absolute value at most $m$, then $z(x)\in\OO\setminus\{0\}$ and
\begin{equation}\label{height}
                  |N(z(x))|\le C_1 m^D
\end{equation}
for a fixed computable integer $C_1\ge1$. Indeed the common coefficient
of the product defining $z(x)$ is a homogeneous polynomial of degree
$h$ in these coordinates with integral coefficients in $\OO$.
The product of its $n$ conjugates is an integer polynomial of degree
$D$. Take the sum of the absolute values of its coefficients.
Nonvanishing is exactly Lemma~\ref{nonzero}.

Call a place $P$ allowed if it lies over $r\nmid M$. At such a place
put $A=\Z_{(r)}\OO$, $\pi=\pi_P$, $k=A/\pi A$, $q=|k|$, and
$Z_H=A/\pi^H A$ for $H\ge1$. An element of $Z_H$ has $H$ digits
in $k$ by successive division.

\begin{lemma}\label{coord}
For each allowed $P$ and each $H\ge1$ there is a computable unital
ring map $\lambda_P:\Lambda\to Z_H$ equal to reduction on scalars
in $\OO$.
\end{lemma}
\begin{proof}
Think of a row as a function on a finite set whose points we have
yet to find. To evaluate at one point we construct a nonzero row
$\bar e$ on which each basis element acts as a scalar.

In $\mathcal B$ over $k$, every element $t$ satisfies $t^q=t$.
For each $a\in k$ form
\[
             L_a(T)=\prod_{b\in k,\ b\ne a}\frac{T-b}{a-b}.
\]
Modulo $T^q-T=\prod_{a\in k}(T-a)$, the $L_a$ are orthogonal
idempotents of sum $1$ and $T L_a=a L_a$. These identities follow
by evaluation at every element of $k$ and division by the displayed
polynomial. For every basis element $t=E_g$ take the list $L_a(t)$.
Multiply the lists, choosing one entry from each. The products sum
to $1$, so choose a nonzero product $\bar e$. Then $\bar e$ is
idempotent and $\bar e t$ is a scalar times $\bar e$ for every $t$.

To read further digits we need only lift the idempotent.
Lift $\bar e$ arbitrarily to a row over $Z_H$. If $v^2-v$ is divisible by
$\pi^j$, then replacing $v$ by $3v^2-2v^3$ preserves its residue
and makes the error divisible by $\pi^{2j}$, since
\[
 (3v^2-2v^3)^2-(3v^2-2v^3)=(v^2-v)^2(4v^2-4v-3).
\]
Iteration gives an idempotent $e$ over $Z_H$. For any row $y$,
choose a first scalar digit $c$ with $ey-ec=\pi y_1$.
Multiplication by $e$ gives $ey=ec+\pi e y_1$. Repeating $H$ times
gives $ey=e\lambda(y)$ for a scalar $\lambda(y)\in Z_H$. It is
unique since one coefficient of $e$ is a unit. Indeed an inverse
modulo $\pi$ lifts by the finite geometric series for an error in
$\pi Z_H$. Uniqueness and $e^2=e$ show that $\lambda$ preserves
addition, multiplication and scalars. Precompose with reduction
of the coefficients of $\Lambda$.
\end{proof}

\paragraph{One coordinate, two readings.}
Return to the three periods on page~\pageref{period:seven}, now over
$k=\F_8$. Choose $t\in k^\times$ of order seven. For $H=1$ we can
take evaluation at $T=t$ since $1+t+\cdots+t^6=0$. Writing
$\beta=t+t^{-1}$, we get
\[
 \lambda(E_1)=\beta,\qquad \lambda(E_2)=\beta^2,\qquad
 \lambda(E_3)=\beta^4 .
\]
The translation $\tau_2$ sends $E_1$ to $E_2=E_1^2$ but fixes every
scalar in $k$. Thus $x=E_1-\beta\cdot1$ gives
$\lambda(x)=0$ and $\lambda(\tau_2 x)=\beta^2-\beta\ne0$.
Indeed $\beta=0$ would give $t^2=1$ and $\beta=1$ would give $t^3=1$.
The same vector therefore gives a zero digit in just one of these readings.

\newpage
\section{Counting pairs of divisors}\label{sec:pairs}

The order of a scalar in $Z_H$ is the number of initial zero
digits, starting at the units digit. It is $H$ for zero. Writing
each nonzero scalar as a power of $\pi$ times a unit shows that
the order of a product is the sum of the orders cut off at $H$.

\begin{proposition}\label{onto}
The map $\psi:\mathcal A\to W$ is an isomorphism.
\end{proposition}
\begin{proof}
Suppose $h>1$ and choose distinct $a,b\in G$. We give incompatible
bounds for the number $A(X)$ of ordered pairs of effective divisors supported
on allowed places with $s=m(D_1)m(D_2)\le X$, for an integer $X\ge1$.

\smallskip
\noindent\emph{Upper bound.}
Use every allowed $P$ with $q_P\le X$ and fix the maps of
Lemma~\ref{coord} at precision $H=1+X+C_1X$. For each pair choose
$m^D\le s<(m+1)^D$. Label the points of $\{0,\ldots,m\}^D$ in
$\Lambda$ by the digits of $\lambda_P(\tau_a x)$ and
$\lambda_P(\tau_b x)$, to the respective depths in $D_1,D_2$.
All depths are at most $X$ and there are at most $s$ labels. A
collision gives a nonzero difference $x$ with entries bounded by $m$.

At each chosen $P$, take the orders of $\lambda_P(\tau_g x)$,
counting an all-zero row as $H$. Their sum is $w_P(z(x))$. Indeed
their product is the scalar reduction of $z(x)$, and
\[
          w_P(z(x))\le |N(z(x))|\le C_1 m^D\le C_1X<H
\]
by \eqref{height}. Thus the sum of the orders has not been truncated.
The two columns for $a,b$, extended by zero elsewhere, give effective
divisors $U,V$ with
\[
             U\ge D_1,\qquad V\ge D_2,\qquad m(U)m(V)\le C_1s .
\]
Only the indices of the factors have to be distinct. We have used
the same coordinate $\lambda_P$ for both.

Each complement $U-D_1,V-D_2$ has mass at most $C_1$. If there are
$N_1$ effective divisors of such mass, the pair can be recorded by
$x$ and the two complements, since $x$ determines both columns.
There are at most $(2\lfloor X^{1/D}\rfloor+1)^D\le3^D X$ vectors.
Thus there are at most $cX$ pairs with $c=3^D N_1^2$.

\smallskip
\noindent\emph{Lower bound.}
For level $j\ge0$ put $k=2^j$ and form
\[
             y=1+M\bigl(4Bk+\sum_i u_i b_i\bigr),
                   \qquad 0\le u_i<k .
\]
At a place over a prime dividing $M$ we have $y\equiv1$, so these
divisors are allowed. Every real conjugate lies strictly
between $3MBk$ and $6MBk$. Within a level, equality of divisors of
$y,y'$ would make $1-y'/y$ integral with every absolute conjugate
$<1$, hence zero by its norm. Across levels the norm intervals
are disjoint. Thus level $j$ gives $b_*^j$ distinct divisors of mass
at most $m_0 b_*^j$, where $b_*=2^n$ and $m_0=(6MB)^n$.

Take $u=c m_0^2$ and $X=m_0^2 b_*^u$. Each cut $j+(u-j)=u$
gives $b_*^j b_*^{u-j}=b_*^u$ pairs. Distinct cuts use disjoint
first levels. The two counts therefore give
\[
      cX \ \ge\ A(X)\ \ge\ (u+1)b_*^u
        = cX+b_*^u .
\]
This contradiction proves $h=1$, and the two group orders agree.
\end{proof}

\paragraph{Where is the construction?}
We computed $G$ before considering either bound. If its table has
more than one entry we can select $a,b$ by inspection. The table
and the integral basis give $C_1$, then $N_1,c,u,X$ and the
precision $H$, in this order. The proof would now put $(u+1)b_*^u$
distinct pairs into $u b_*^u$ places. Thus the finite alternative
$h>1$ is excluded at a specified integer. Searching the table of
$\psi$ gives a preimage of each tuple of residues.

\newpage
\section{From local witnesses to one global norm}

For $b\in\Q^\times$, Section~\ref{sec:obstructions} and
Proposition~\ref{onto} give the following criterion.
\begin{equation}\label{criterion}
 b\in N(L^\times)
 \quad\Longleftrightarrow\quad
 \bigl(\forall\ell,\ f_\ell\mid v_\ell(b)\bigr)
 \quad\text{and}\quad
 \bigl(\forall\ell\in S,\ t_\ell(b)=1\bigr).
\end{equation}
Only primes occurring in $b$ need be examined for the first test.
If just one prime ramifies, $S$ is empty and this test alone suffices.

For the reverse implication, form any signed pair of mass $b$.
Its image in $\mathcal A$ maps to $1$, so is zero. The procedure
in Section~\ref{sec:obstructions} returns an element of norm $b$.

\paragraph{What is a genus?}
Choose a representative of each divisor class and apply the residue
tests to its signed mass. The answers are independent of the choice.
In the language of genus theory, the classes giving the same answers
form a \emph{genus}. We have proved that two classes belong to the
same genus exactly when the quotient of the two masses is a norm.
The \emph{principal genus} consists of the classes giving $1$ in
every test, hence precisely the differences $\sigma c-c$ in $\mathcal C$.
For the role of Proposition~\ref{classcount} in the genus theory of
Furtwängler and Takagi see Lemmermeyer~\cite[\S\S\,10--11]{Lem}.

For the local-to-global implication it suffices to approximate
one integer norm. We use a modulus large enough to preserve both
the order and the first nonzero digit at the relevant primes.

\begin{lemma}\label{congruence}
Let $c$ be a nonzero integer. If $y\in\OO$ satisfies
$N(y)\equiv c\bmod c^2 M^2$, then $c$ is a norm.
\end{lemma}
\begin{proof}
For $|c|M^2=1$ take $c$ itself, since $n$ is odd. Otherwise
$N(y)/c=1+cM^2 j$ for some integer $j$, and this is nonzero.
It is a unit with residue $1$ at every prime dividing $cM$.
Thus $c$ has the same valuations as $N(y)$ at primes dividing $c$,
and the same retained tests. At all other primes its valuation is
zero. Apply \eqref{criterion}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Put $t=ud^{n-1}M$. For each prime $\ell\mid t$ take a witness
\eqref{point}, with exponent $e_\ell'$ and row $x_{\ell,k}$.
Let $E$ be the maximum of these exponents and $0$, and put
\[
           D=t^E,\qquad c=b(dD)^n=\varepsilon u d^{n-1}D^n,
           \qquad c^2 M^2=t^{2+2nE}.
\]
For each $\ell\mid t$ read the integral coordinates of $x_{\ell,k}$
modulo $\ell^k$ at the precision
\[
      k=(2+2nE)v_\ell(t),\qquad
      y_\ell=d(D/\ell^{e_\ell'})x_{\ell,k}\in\OO .
\]
Multiplying the congruence in \eqref{point} by
$d^{n-1}(D/\ell^{e_\ell'})^n$ gives $N(y_\ell)\equiv c\bmod\ell^k$.
Use the Chinese remainder construction on each integral coordinate
to obtain $y$ with these residues. The norm respects congruence, so
Lemma~\ref{congruence} supplies a $z$ with $N(z)=c$.
Then $w=z/(dD)$ has norm $b$. This includes empty support, where
the congruence has modulus one.

Conversely, suppose $N(w)=b$. Choose a positive integer clearing
the coordinates of $w$ and write it as $\ell^e h$ with $\ell\nmid h$.
Take $x_k$ equal to $\ell^e h w$ times an integer inverse of $h$
modulo $\ell^k$. The inverses agree at lower precisions. Taking
norms and using $dN(w)=\varepsilon u$ gives \eqref{point} at each
prime.
\end{proof}

\paragraph{How much local information is used?}
After the exponents $e_\ell'$ have been supplied, one residue class
at the displayed precision suffices for each $\ell\mid t$. In fact
the proof uses only the norm congruence for that class. There is no
need to check that it extends to a compatible row. The goal is to
produce a global element with the given norm, with no requirement
that it agree with the chosen local elements.

\newpage
\section{Two cubic examples}\label{sec:cubics}

\paragraph{One ramified prime.} Take
\[
          F=X^3-3X+1,\qquad \theta=2-X-X^2.
\]
The possible rational roots $1,-1$ both fail, so $F$ is irreducible.
Using $\alpha^3=3\alpha-1$ gives
\[
  \theta(\alpha)=2-\alpha-\alpha^2,\qquad
  \theta(\theta(\alpha))=\alpha^2-2,\qquad
  \theta(\alpha^2-2)=\alpha .
\]
The two displayed conjugates of $\alpha$ are roots, as is seen by
dividing $F$ by $X-\alpha$ and checking their sum and product.
On the basis $1,\alpha,\alpha^2$ one computes
\[
  N(\sigma\alpha-\alpha)=N(2-2\alpha-\alpha^2)
    =\det\begin{pmatrix}2&1&2\\-2&-1&-5\\-1&-2&-1\end{pmatrix}=-9 .
\]
Section~\ref{sec:ram} therefore leaves only
$3$ as a possible ramified prime. Proposition~\ref{classcount}
forces it to ramify. Thus $M=1$ and there are no residue tests.

Which numbers of the form $\varepsilon 2^r3^s$, with
$\varepsilon=\pm1$ and $r,s\in\Z$, are norms?
Modulo $2$ the cubic $F$ has no root in $\F_2$, so it is irreducible.
The image of $\alpha$ in any residue field above $2$ therefore
generates a field of degree $3$ over $\F_2$. Thus $2$ is inert and
$f_2=3$. At $3$ we have total ramification, so $f_3=1$.
Criterion~\eqref{criterion} gives
\[
       \varepsilon 2^r3^s\in N(L^\times)
       \quad\Longleftrightarrow\quad 3\mid r .
\]
In particular $2$ is not a norm, whereas $N(2-\alpha)=F(2)=3$.
For $r=3m$ the solution is explicit. Since $N(q)=q^3$ for
$q\in\Q$, we have
\[
       N\bigl(\varepsilon 2^m(2-\alpha)^s\bigr)
       =\varepsilon 2^{3m}3^s .
\]

How much precision would suffice to decide the case $b=3$?
For an integral local witness we have $t=3$, $E=0$ and $k=2$.
By Lemma~\ref{congruence} it suffices to find $y\in\OO$ with
$N(y)\equiv3\bmod 9$. For instance $N(8-\alpha)=F(8)=489\equiv3\bmod 9$.
Thus $8-\alpha$ and $2-\alpha$ have the same norm modulo $9$
although they are distinct modulo $9\OO$.

\paragraph{Two ramified primes, continued.}
Return to the example of Section~\ref{sec:classes} on
page~\pageref{ex:seven}. We found the ramified primes $3,7$ and
\[
           N(\alpha-1)=15,\qquad N(\alpha-2)=35 .
\]
Omit $3$ and take $M=7$. Since $f_3=f_5=f_7=1$, every number
$b=\varepsilon 3^r 5^s 7^t$ with $r,s,t\in\Z$ passes the exponent
test. To apply the residue test first divide out $35^t$, a norm
with the correct exponent at $7$. This leaves $\varepsilon 3^r5^{s-t}$.
The nonzero cubes modulo $7$ are $\{\pm1\}$. As $3\cdot5\equiv1\bmod7$
and $3$ has order three up to sign, we obtain
\[
 b\in N(L^\times)\quad\Longleftrightarrow\quad r-s+t\equiv0\bmod3 .
\]
For $s-r-t=3m$ one can check the answer directly,
\[
           b=N\bigl(\varepsilon(\alpha-1)^r(\alpha-2)^t5^m\bigr).
\]
Thus $1,5,25$ give all three genera, with answers
$\{\pm1\},\{\pm2\},\{\pm3\}$ respectively. The masses $3$ and $25$
give the same answer since $25\equiv-3\bmod 7$. In agreement with
the criterion, $3/25=N((\alpha-1)/5)$.

\newpage
\section{What is represented in Unit}

The entry point is \texttt{output/cyclic-valuations/ValHasse.seg}.
Unit takes the cyclic extension in Abel's presentation and constructs
the Galois action by substitution as in Section~\ref{sec:abel}.
The ground field is given as a decidably ordered field with a
rational presentation of each element. The polynomial is written
$X^n-\sum_{i<n} f_i X^i$. Elements are tuples of $n$ coefficients,
with multiplication reduced by this polynomial. Irreducibility is
supplied as the assertion that the product of two nonzero tuples is
nonzero. Oddness and primality of $n$ are supplied. The operation
\texttt{check} decides whether the proposed tuple $\theta$ is a
second root distinct from $X$.

\texttt{ValAbelPresentation} constructs the ordered cyclic field.
The integral basis, ordinary primes, valuation tables and ramification
bound are constructed in the development, including
\texttt{ValArith}, \texttt{ValAtTable} and \texttt{ValAtBound}.
\texttt{ValPrimeTheorem} assembles the signed count, period tables,
pair count and norm criterion. In particular \texttt{ValPairUpper}
encodes each pair by its box difference and two complements.
\texttt{ValPairCount} applies the finite pigeonhole principle to
the $(u+1)b_*^u$ pairs and $u b_*^u$ possible codes at the single
cutoff of Section~\ref{sec:pairs}. The analytic comparison on
page~\pageref{sec:comparison} plays no part in this proof.

For a nonzero ground element, \texttt{Target.hasse} gives the two
implications of Theorem~\ref{main} and \texttt{Target.supported}
gives the finite-support version. The forward construction returns
a nonzero tuple with the stated norm. The local input in
\texttt{ValHassePoint} is exactly the compatible congruences
\eqref{point}. The interpretation by completed scalar extension in
Section~\ref{sec:integers} explains the mathematics of this definition.
A comparison with a separate library of $\ell$-adic fields lies
outside the formal statement.

\paragraph{Following the construction.}
The five questions on page~\pageref{ex:seven} lead to two different
finite searches. First we enumerate representatives and decide
equality of classes. This supplies a table even before we know that
the residue answers suffice. Once the counting argument proves
injectivity we can use this same list to recover an element.
The very large cutoff is a bound in the proof of correctness.
Finding a generator for a specific input only requires the earlier
class and generator searches.

\paragraph{Scope of the appendices.}
Appendix~\ref{app:fields} gives a second use of the count of pairs.
It treats prime degree over an arbitrary number field, including
degree two. It assumes effective arithmetic of number fields.
Appendix~\ref{app:split} explains why changing the base field is
essential for the application to central simple algebras. Both
appendices are mathematical arguments beyond the Unit development.

\paragraph{Preparation of the note.}
Thierry Coquand proposed the problem and directed the investigation.
OpenAI Codex helped develop the proofs, drafted and revised the text,
and wrote and tested the Unit formalisation. The argument using
quotients of modules in Appendix~\ref{app:split} was suggested in
comments on an earlier version.

\newpage
\appendix
\section{Prime degree over a number field}\label{app:fields}

The count of pairs can be used to find a prime at which a given
element fails to be a $p$-th power. This supplies the auxiliary
primes for a different proof of the norm theorem. We include the
prime $2$ because the application in Appendix~\ref{app:split}
requires every prime degree.

\subsection{Changing the base field}\label{nf:base}

\begin{theorem}\label{nf:main}
Let $L_0/K_0$ be a cyclic extension of number fields of prime
degree $p$. If $b\in K_0^\times$ is a norm at every place, one can
find $x\in L_0^\times$ with $N_{L_0/K_0}(x)=b$.
\end{theorem}

Here a local norm is the norm from the product of the fields above
the given place. Since these fields are isomorphic, one may multiply
the entries in any one of them. At a real place passing to complex
places the condition is positivity, since $\C^\times$ has norm
group $\R_{>0}$ over $\R$. This can occur only for $p=2$. All other
infinite places split.
We use the usual effective arithmetic of number fields, including
integral bases, ideal factorisation, residue fields and polynomial
factorisation over number fields.

Abel's presentation of the extension still applies. Take a monic
irreducible $f\in K_0[X]$ of degree $p$, and a second root
$\theta(\alpha)\ne\alpha$ in $K_0(\alpha)$ of the same polynomial.
Substitution defines a nonidentity automorphism. The trace
calculation of Section~\ref{sec:abel} works over $K_0$ and shows
that its order is $p$. Conversely any element moved by a generator of
$\operatorname{Gal}(L_0/K_0)$ generates the field and supplies such a pair
$f,\theta$.

Over $\Q$ the prime exponents of a nonzero number determine it up to
sign. Over $K_0$ the ideal $(b)$ determines $b$ only up to a unit,
and an arbitrary ideal may have no generator. Moreover there may
be several primes over $p$, or no ramified prime at all. The choice
of one ramified prime to omit in Section~\ref{sec:tests} no longer works in general.

First put $K=K_0(\zeta_p)$ and $L=L_0K$, where $\zeta_p$ is a
primitive $p$-th root of unity. Since $d=[K:K_0]$ divides $p-1$,
$L/K$ is cyclic of degree $p$. Local solutions extend by scalars.
If $N_{L/K}(y)=b$, choose integers $i,j$ with $di+pj=1$. Then
\[
       x=N_{L/L_0}(y)^i b^j,\qquad N_{L_0/K_0}(x)=b^{di+pj}=b
\]
by the two ways of taking the norm down to $K_0$.

\paragraph{A change in the use of the count.}
In Section~\ref{sec:periods} the periods were needed to construct a
table with the right power maps from a hypothetical missing answer.
Here the extra roots of unity allow us to write down an auxiliary
field directly. We shall apply the same count to $F(\sqrt[p]{u})/F$
for a known field $F$ containing $\zeta_p$. If $u$ fails to be a
$p$-th power in $F$, the count will find a prime at which even
its residue fails to be a $p$-th power.

We shall work with numbers which are units outside a finite set
$S$ of places. The main idea is to enlarge $S$ by carefully chosen
primes which split in $L$. This supplies more numbers to test
without adding any local norm conditions. The choice follows the
algebraic proof of the second inequality in~\cite[VII, \S6]{Milne}
and~\cite[Claims~23.4--23.9]{MIT}. We give the argument in terms
of elements and ideals. Section~\ref{nf:chevalley} explains the
inequalities after the proof, so that no knowledge of class field
theory is required.

\newpage
\subsection{Counting units up to norms}\label{nf:global}

For a finite extension $F/K$ and a finite set $R$ of places of
$K$ containing the infinite places, put
\[
 U_R(F)=\{a\in F^\times:\ord_w(a)=0\text{ for every }w\notin R_F\},
\]
where $R_F$ consists of the places of $F$ above $R$. These are
the $R$-units. We shall use their rank $|R_F|-1$ and the finiteness
of the group of roots of unity. We recall how to obtain these facts
by boxes in Section~\ref{nf:units}.

Choose $S$ containing the infinite places, the primes above $p$,
the ramified primes of $L/K$, and the primes occurring in $(b)$.
Include also primes generating the ideal class group of $K$.
Thus any prescribed finite list of exponents outside $S$, extended
by zero, is realised there by an element of $K^\times$. Indeed
multiply the corresponding fractional ideal by a product of powers
of primes in $S$ to make it principal.

\begin{lemma}\label{nf:unit}
Let $R\supseteq S$ and let $E/K$ be cyclic of degree $p$, unramified
outside $R$. If $t$ of the $r=|R|$ places do not split in $E$, then
\[
                  |U_R(K)/N_{E/K}U_R(E)|=p^{t-1}.
\]
In particular $t\ge1$.
\end{lemma}
\begin{proof}
Write $A=U_R(E)$, $U=U_R(K)$, $B=\ker(N:A\to U)$ and
$\delta y=\sigma(y)/y$ for a generator $\sigma$ of the group.
We have $B=\delta A$. Indeed by Hilbert~90 an element $x$ of $B$
is $\delta y$ for $y\in E^\times$. To see this put $T(z)=\sigma(z)/x$.
Since $T^p=1$, the sum $1+T+\cdots+T^{p-1}$ takes its values in
the fixed space of $T$. It cannot vanish on a power basis. It is
a linear combination of the $\sigma^i$ with first coefficient one,
and their matrix on this basis is Vandermonde with distinct nodes.
Take any nonzero value $y$.

The exponents of $y$ outside
$R_E$ are constant above each prime of $K$. There is no ramification
there. Dividing $y$ by an element of $K^\times$ with these exponents
makes it an $R$-unit without changing $\delta y$.

The maps $N$ and $\delta$ now give respectively
\[
              NA/U^p\simeq A/(UB)\simeq B/\delta B .
\]
For the first map the kernel on $A$ consists of elements $y$ with
$Ny=u^p=Nu$ for some $u\in U$, so $y/u\in B$. For the second,
$\delta y=\delta b'$ for some $b'\in B$ means $y/b'\in U$.

As $U^p\subseteq NA$, the rank of $B$ is
$|R_E|-r=(p-1)(r-t)$. On $B$ modulo torsion, in additive notation,
$1+\sigma+\cdots+\sigma^{p-1}$ vanishes. This polynomial is irreducible
over $\Q$ by translating by one and applying Eisenstein. Thus the
absolute determinant of $\sigma-1$ on the free part is $p^{r-t}$,
by evaluating the characteristic polynomial at one.

On the finite torsion subgroup of $B$, the kernel of $\delta$ is
$\mu_p$, the $p$-th roots of unity in $K$. The cokernel therefore
has order $p$ as well. Since $\delta$ is injective on the free
quotient, these indices multiply. Thus $|B/\delta B|=p^{r-t+1}$.
Finally $|U/U^p|=p^r$ by the rank and $|\mu_p|=p$. Division gives
the assertion.
\end{proof}

The lemma applies also to auxiliary extensions $E$. We only needed
to make ideals principal outside $S$ in the base field $K$.

The ranks suffice to obtain presentations from the generating lists
of Section~\ref{nf:units}. For $m$ generators of a group of rank $d$,
enumerate relations until $m-d$ independent ones have appeared.
Their rational span meets $\Z^m$ in a lattice containing the full
relation group. The lattice modulo the known relations is finite by
integer elimination. Test one word per coset to obtain all relations.

\newpage
\subsection{Two local counts}\label{nf:local}

At a finite place $v$ put $F=K_v$, with ring $O$, uniformiser $\pi$
and residue field $k_v$. We count classes in $F^\times$ first up to
$p$-th powers, then up to norms. The argument also works in the
henselisation.

\begin{lemma}\label{nf:powers}
We have $|F^\times/F^{\times p}|=p^2|O/pO|$.
If $v\nmid p$, reduction identifies $O^\times/O^{\times p}$
with $k_v^\times/k_v^{\times p}$, of order $p$.
\end{lemma}
\begin{proof}
For $m>\ord_v(p)$ put $V=1+\pi^m O$. The polynomial
$((1+\pi^m X)^p-1)/(p\pi^m)$ reduces to $X$. Hensel's lemma
gives a bijection by $p$-th powering from $V$ to $1+p\pi^m O$.
Hence $[V:V^p]=|O/pO|$. On the finite quotient $O^\times/V$ the
map into $O^{\times p}/V^p$ by powering has kernel $\mu_p V/V$
of size $p$. This gives the unit index, and the valuation adds a
factor $p$. Away from $p$ take $m=1$.
\end{proof}

\begin{lemma}\label{nf:localnorm}
For a cyclic field extension $D/F$ of degree $p$ the index
$[F^\times:N D^\times]$ is $p$.
\end{lemma}
\begin{proof}
The key at wild primes is to choose a convenient lattice.
A generator $\sigma$ is diagonalisable since $X^p-1$ splits over
$F$ with simple roots. Take an integral eigenvector $z\ne0$
with eigenvalue different from one. The powers $1,z,\ldots,z^{p-1}$
have distinct eigenvalues and form a basis. So do the conjugates
of $a=1+z+\cdots+z^{p-1}$ by the Vandermonde determinant.
The lattice $\Lambda=\sum_{i=0}^{p-1} O\sigma^i a$ may be smaller
than $\OO_D$. Its fixed part is $cO$ with $c=\Tr(a)=p$.

Choose $m>\ord_v(c)$ with $\pi^m\Lambda^2\subseteq\pi\Lambda$.
Then $V=1+\pi^m\Lambda$ is a subgroup of finite index in
$A=\OO_D^\times$ (multiplication by its members on $\Lambda$ is
the identity modulo $\pi$). Its fixed group is $1+\pi^m cO$.
It equals $NV$ since
\[
        (N(1+\pi^m a X)-1)/(\pi^m c)\equiv X\pmod\pi .
\]
The choice of $m$ kills the higher coefficients modulo $\pi$.
Apply Hensel's lemma for each value in $O$. This is the trace
calculation of~\cite[Lemma~3.1]{WeilEight} on a smaller lattice.

We next prove $\ker(N|_V)=\delta V$. For $u=1+\pi^m b\in V$ of norm
one we want $\sigma y=uy$ with $y=1+\pi^m h$ and $h\in\Lambda$.
Write $h=\sum_{i=0}^{p-1}h_i\sigma^i a$. The equation becomes
\[
       R(h)=b,\qquad R(h)=\sigma h-uh=(\sigma-1)h-\pi^m b h .
\]
The last term belongs to $\pi\Lambda$ since $b,h\in\Lambda$.
The action of $\sigma$ shifts each coefficient one place forward.
Thus modulo $\pi$ the first
$p-1$ coordinates of $R(h)$ are the differences $h_{i-1}-h_i$
for $0\le i<p-1$, with $h_{-1}=h_{p-1}$.
Set $h_{p-1}=0$. The remaining square matrix is lower triangular
modulo $\pi$ with diagonal $-1$. Its determinant is a unit, so we
can solve these $p-1$ equations exactly over $O$.

Why does this solve the last equation too? Over $F$, Hilbert~90
gives a nonzero vector in $\ker R$, so the last row is a linear
combination of the first $p-1$ independent rows. The right hand
side satisfies the same relation since $R(-\pi^{-m})=b$.
Thus our integral solution gives $y\in V$ with $\delta y=u$.
Conversely every $\delta y$ has norm one.

Consequently $A^\sigma/NA$ and $\ker(N|_A)/\delta A$ are unchanged
on replacing $A$ by $A/V$. Indeed lift a fixed coset by correcting
its difference in $\delta V$, and a norm-one coset by correcting
its norm in $NV$. For injectivity, a fixed element which becomes
a norm differs from a norm by an element of $V^\sigma=NV$.
The same argument for a norm-one element uses $\ker(N|_V)=\delta V$.

On the finite group $C=A/V$ both orders are
$|C|/(|NC|\,|\delta C|)$. Hilbert~90 identifies the second group
for $A$ with $D^\times/(F^\times A)$ via $y\mapsto\delta y$, since
all elements of norm one are units. Its order is the ramification
index $e$, by taking valuations in $D$. Thus $[O^\times:NA]=e$.
Finally $\ord_v(Ny)=f\ord_D(y)$, with $f$ the residue degree.
This gives $[F^\times:N D^\times]=ef=p$.
\end{proof}

\newpage
\subsection{Finding a prime by counting pairs}\label{nf:pairs}

We adapt the count of Section~\ref{sec:pairs} to an arbitrary base field.
Write $\Nm I$ for the absolute norm of a nonzero integral ideal.

\begin{lemma}\label{nf:find}
Let $H/F$ be a nontrivial cyclic extension of number fields.
Outside any prescribed finite set of primes of $F$ one can find a
prime which does not split completely in $H$. There is an explicit
bound for its absolute norm.
\end{lemma}
\begin{proof}
For a field $J$ of degree $d$ choose an integral basis $b_i$ and an
integer $B_J>1$ greater than $\sum_i|\tau b_i|$ for every embedding
$\tau:J\to\mathbb C$. Given $I$ in $J$, take
$m^d\le\Nm I<(m+1)^d$. Two distinct elements $\sum_i a_i b_i$,
$0\le a_i\le m$, agree modulo $I$. Their difference $x$ satisfies
\[
      (x)=IC,\qquad \Nm C\le B_J^d,\qquad |x_i|\le m
\]
with $x_i$ its coordinates. Let $c_J$ be $3^d$ times the number of
integral ideals of norm at most $B_J^d$. This list is finite by
enumerating sublattices of bounded index. As $x,C$ determine $I$,
at most $c_J X$ ideals have norm at most $X$ for any integer $X\ge1$.

Now put $d=[F:\Q]$, $B=B_F$. Take an integer $M\ge1$ divisible by
the rational primes under the excluded primes. For $k=2^j$ use the
elements of $F$ given by
\[
         y=1+M\bigl(4Bk+\sum_i a_i b_i\bigr),\qquad 0\le a_i<k .
\]
Their divisors avoid the excluded primes. For every embedding
$3MBk<|\tau y|<6MBk$ by the triangle inequality. If $(y)=(y')$
at one level then $1-y'/y$ is integral with all absolute conjugates
less than one, hence zero. Different levels have disjoint norm
intervals. Thus level $j$ gives $q^j$ distinct ideals of norm at
most $m_0 q^j$, where $q=2^d$ and $m_0=(6MB)^d$.

Take $u=c_Hm_0^2$ and $X=m_0^2q^u$. Combining levels $j$ and
$u-j$ for $0\le j\le u$ gives $(u+1)q^u>c_H X$ distinct ordered
pairs of ideals of $F$ with product of norms at most $X$.
Suppose all primes of norm at most $X$ outside the excluded set
split completely. Choose
two distinct primes above each one. Put the exponents of the first
ideal on the first primes and those of the second on the second
primes. This encodes each pair by an ideal of $H$ of that same
product norm, contradicting the upper bound. Testing the finite
list up to $X$ therefore succeeds.
\end{proof}

In particular, suppose $\mu_p\subset F$ and $a\in F^\times$ is
not a $p$-th power. Apply the lemma to $H=F(\sqrt[p]{a})$,
excluding primes over $p$ and primes in $(a)$. A nonsplit prime
found there witnesses that $a$ is not a $p$-th power in its residue
field. Indeed a residue root would lift by Hensel's lemma and give
all $p$ roots. The extension has degree $p$, since it is a splitting
field and its nontrivial Galois group embeds in $\mu_p$ by sending
$\tau$ to $\tau(\sqrt[p]{a})/\sqrt[p]{a}$.

Here the auxiliary field $H$ is given. This simplifies the upper
bound in Section~\ref{sec:pairs}. Suppose a prime occurs to exponents
$i,j$ in the two ideals. We simply put $i,j$ on two distinct primes
above it. In the main proof we had to recover those two exponents
from two readings of one vector and two bounded corrections.
\begin{center}
\begin{tabular}{@{}ll@{}}
\hline
Proposition~\ref{onto} & Lemma~\ref{nf:find} applied to $a$ \\ \hline
A missing residue answer & An element $a\notin F^{\times p}$ \\
The period table & The Kummer extension $F(\sqrt[p]{a})$ \\
Two translated coordinates & Two primes above each split prime \\
Too many pairs for the table & Too many pairs for complete splitting \\ \hline
\end{tabular}
\end{center}

\newpage
\subsection{The auxiliary primes}\label{nf:aux}

Our aim is to detect $p$-th powers of $R$-units by looking only at
$S$, even after enlarging $S$ to $R=S\cup T$. A prime in $T$
will allow one new exponent in $R$-units. To control this exponent
we require the old $S$-units to supply all possible unit residues
there up to $p$-th powers.

As in the proof of
Lemma~\ref{nf:localnorm}, choose an eigenvector $z$ of a generator of
$\operatorname{Gal}(L/K)$ with nontrivial eigenvalue. Thus
$L=K(z)$ with $z^p=a\in K^\times$. Include the support of $(a)$
in $S$ and put $s=|S|$, counting each infinite place once.
The group $U_S(K)/U_S(K)^p$ is a vector
space of dimension $s$ over $\F_p$. Its elements becoming $p$-th
powers in $L$ form exactly the line spanned by $a$. Indeed a $p$-th
root in $L$ must be an eigenvector, hence a multiple of some $z^i$
by a scalar in $K$. That scalar is an $S$-unit by taking valuations.

\begin{lemma}\label{nf:T}
One can choose $s-1$ primes $T$ outside $S$, split in $L$, such that
\[
       U_S(K)\longrightarrow
       \prod_{v\in T} k_v^\times/k_v^{\times p}
       \quad\text{is onto}.
\]
\end{lemma}
\begin{proof}
Start with $T$ empty. While the kernel modulo $p$-th powers is
larger than the line spanned by $a$, choose $u$ in the kernel
outside that line. By Section~\ref{nf:pairs} applied over $L$, find a
prime $w$ outside $S_L\cup T_L$ where the residue of $u$ is not
a $p$-th power. Its restriction $v$ to $K$ must split in $L$.
Otherwise $k_w$ has degree $p$ over $k_v$ since $v$ is unramified.
If $q=|k_v|$, then
$q\equiv1\bmod p$ and $p$ divides $1+q+\cdots+q^{p-1}$. Thus
for every $h\in k_v^\times$ we have
\[
          h^{(q^p-1)/p}
           = (h^{q-1})^{(1+q+\cdots+q^{p-1})/p}=1.
\]
Every such $h$ is a $p$-th power in $k_w^\times$ by cyclicity.
This contradicts the choice of $w$.

Adding $v$ imposes one independent condition, since it detects $u$
and its target has order $p$. It preserves the line of $a$ since
$v$ splits. After $s-1$ steps the rank equals the target dimension.
\end{proof}

\paragraph{Example.}
Take $K=\Q(\zeta_3)$, $L=\Q(\zeta_9)$, $a=\zeta_3$ and $b=1-\zeta_3$.
Take just the complex place and the prime $(b)$ over $3$ in $S$.
Indeed $\Z[\zeta_3]$ is Euclidean by rounding the two coordinates,
and $X^3-\zeta_3$ has discriminant supported at $3$.
One auxiliary prime suffices. At the prime over $19$ with
$\zeta_3\mapsto7$, $X^3-7$ splits since $4^3\equiv7$ and the cube
roots of unity are present. The unit $b$ away from $3$ reduces to
$13$, which fails the cube test since $13^6\equiv11\bmod 19$.
Thus this prime detects the required independent class. In fact
$b=N_{L/K}(1-\zeta_9)$.

\begin{lemma}\label{nf:inj}
Put $R=S\cup T$. If $x\in U_R(K)$ is a $p$-th power in $K_v$
for all $v\in S$, then $x\in U_R(K)^p$.
\end{lemma}
\begin{proof}
Otherwise $E=K(\sqrt[p]{x})$ has degree $p$, splits at $S$ and is
unramified outside $R$ since $X^p-x$ has unit discriminant there.
Suppose $t$ primes of $T$ do not split in $E$. By Lemma~\ref{nf:localnorm}
the product of their local norm quotients has order $p^t$.

The $R$-units map onto this product. At unramified nonsplit primes
the valuation modulo $p$ gives the quotient, since $e=1$ and
$f=p$ in the proof of Lemma~\ref{nf:localnorm}. Prescribe these
valuations and zero at the remaining primes of $T$, using the
choice of $S$.

At ramified primes of $T$ the residue degree is one,
so units represent every norm coset by adjusting the valuation
by a norm. Unit $p$-th powers are norms. By Lemmas~\ref{nf:powers}
and~\ref{nf:T} we can therefore correct all these unit classes at once
by an $S$-unit. This preserves the unramified answers.

The map factors through $U_R(K)/N_{E/K}U_R(E)$, of order $p^{t-1}$
by Lemma~\ref{nf:unit}, which also gives $t\ge1$. This is impossible.
\end{proof}

\newpage
\subsection{From the local answers to a norm}

\begin{proof}[Proof of Theorem~\ref{nf:main}]
Keep $R=S\cup T$. For each $v\in S$ choose $w$ above $v$ in $L$.
Consider the two successive maps
\[
 U_R(K)/U_R(K)^p\ \longrightarrow\
 P=\prod_{v\in S} K_v^\times/K_v^{\times p}\
 \longrightarrow\ W=\prod_{v\in S}K_v^\times/N_{L_w/K_v} L_w^\times .
\]
The first is injective by Lemma~\ref{nf:inj}. Its source has order
$p^{|R|}=p^{2s-1}$. The middle group has order $p^{2s}$.
Let $r_1,r_2$ count the real and complex places of $K$. At each
complex place all elements are $p$-th powers. A real place can
occur only when $p=2$ since $K$ contains $\zeta_p$. There the
quotient by squares has order two. Lemma~\ref{nf:powers} gives
a factor $p^2$ at each finite place of $S$, times the product
\[
    \prod_{v\mid p}|\OO_{K_v}/p\OO_{K_v}|
           =|\OO_K/p\OO_K|=p^{[K:\Q]} .
\]
The exponent of $p$ is therefore
\[
      2(s-r_1-r_2)+[K:\Q]+r_1=2s.
\]
The second map is onto, since $p$-th powers are local norms.
Consequently the image of $U_R(K)$ in $W$ has index at most $p$.

Let $t$ count the nonsplit places of $S$ in $L$. The group $W$ has
order $p^t$ by Lemma~\ref{nf:localnorm} and the sign test at a
real place which becomes complex. All added primes split, so the
count in Lemma~\ref{nf:unit} for $L/K$ uses the same $t$. The map
\[
                 U_R(K)/N_{L/K}U_R(L)\longrightarrow W
\]
has source of order $p^{t-1}$ and image of order at least $p^{t-1}$.
It is injective. Our $b$ belongs to $U_R(K)$ and maps to the identity.

For an explicit answer, run through representatives $u$ of
$U_R(L)/U_R(L)^p$ until $b/N_{L/K}(u)=c^p$ with $c\in K$.
This succeeds since $b$ is a norm of an $R$-unit and replacing that
unit by its representative changes the norm by a $p$-th power.
Then $y=cu$ has norm $b$. Descend as in Section~\ref{nf:base}.
\end{proof}

\paragraph{Finite local information.}
Only the places in $S$ were tested. At a finite place $v$,
put $e_v=\ord_v(p)$ with valuation normalised to have group $\Z$.
By the proof of Lemma~\ref{nf:powers}, $1+\pi^{2e_v+1}\OO_{K_v}$
consists of $p$-th powers. Thus for a local approximation $y_v$ it
suffices to check
\[
        \ord_v(N(y_v)-b)\ \ge\ \ord_v(b)+2e_v+1 .
\]
This makes $N(y_v)/b$ a $p$-th power. If the local solution is
given over $K_0$, take its scalar extension first. For example, for
a denominator $\pi^h$ such that $z_v=\pi^h y_v$ is integral and
$\pi^{ph}b$ is integral, it suffices to read $z_v$ modulo
$\pi^k$ where
\[
                 k=ph+\ord_v(b)+2e_v+1 .
\]
Indeed the determinant norm preserves congruences in an integral
basis, and $N(z_v)=\pi^{ph}N(y_v)$ in the local algebra of rank $p$.

The argument has used the count of pairs only to find a prime
detecting a failure to be a $p$-th power. The field in that count
is explicitly given by a binomial over $L$. Thus no construction of
a field from a quotient of a ray class group is needed.
The numerical bound in Section~\ref{nf:pairs} can be very large. In
practice one can try small primes first, checking the residue of
$u$ and the splitting of the prime directly. The bound proves
that this finite search succeeds.

\newpage
\subsection{Obtaining the unit groups}\label{nf:units}

For completeness we justify the rank and the finite lists used
above, treating real and complex places together. Let $F$ have
degree $d$ and $a$ infinite places. For an infinite place $i$ let
$d_i=1$ for a real embedding and $d_i=2$ for a conjugate pair.
Write $|x|_i$ for the ordinary modulus. Then $\sum_i d_i=d$ and
$|N_{F/\Q}(x)|=\prod_i|x|_i^{d_i}$. Comparisons of real algebraic
numbers suffice. A bound on $\max_i|x|_i$ gives a finite list
of integral $x$ by the inverse embedding matrix.

Suppose $a>1$. For each $i$ construct a unit $\eta_i$ with
$|\eta_i|_i>1$ and $|\eta_i|_j<1$ for $j\ne i$.
Take $B$ as in Section~\ref{nf:pairs}. Given an integer $Q\ge1$ put
$D=2BQ$ and $m=D^{d-d_i}$. Use the $(m+1)^d$ elements with
coordinates from $0$ to $m$ on an integral basis. Each of the
$d-d_i$ real coordinates away from $i$, counting both parts of a
complex coordinate, lies in $(-Bm,Bm)$. Use $D^d$ equal intervals
in each. There are $(D^d)^{d-d_i}=m^d$ labels, so a collision gives
$x\ne0$ with
\[
              |x|_i<Bm,\qquad
              |x|_j<4Bm/D^d=4B/D^{d_i}\quad(j\ne i).
\]
Thus $|N_{F/\Q}(x)|\le B^{d_i}(4B)^{d-d_i}$ independently of $Q$.
Start with $Q=1$ and each time take $Q$ large enough to decrease
all the moduli away from $i$ strictly. The ideals $(x)$ lie on a
fixed finite list. On repetition divide the later element by the
earlier one to obtain $\eta_i$.

Any $a-1$ of the $\eta_i$ are independent. In a relation between
two nonempty products with disjoint supports the common value would
contract everywhere. A single nonempty product omitting an index
contracts there. Conversely, start at $1$ and repeatedly multiply
by $\eta_i$ at a coordinate of modulus at most one. All coordinates
stay bounded by $B'=\max_i|\eta_i|_i$. Repetition gives a relation,
necessarily involving every index. Thus the group generated has
rank $a-1$. It has finite index in the units. Indeed above the
bound $B'$ the same operation strictly decreases the maximum,
so bounded units complete the generating list. For $a=1$ the units
are already bounded by one.

More generally, an integral ideal of norm $h$ has a generator if
and only if it has one of maximum modulus at most $\max(B',h)$
(take $B'=1$ if $a=1$). The same reduction applies, since above
this bound some coordinate has modulus less than one. This decides
principality. The complements $C$ in Section~\ref{nf:pairs} represent
the inverse ideal classes, giving the class group by finite tests.
The valuation vectors of $R$-units at the finite places of $R_F$
form the kernel of the map from the free group on these places
to the ideal class group. It has finite index. Lifting a basis by
the generator test adds one rank per finite place and gives the
required generating list. To list representatives modulo $p$-th
powers take exponents from $0$ to $p-1$ on this list. Equality
of classes is tested by factoring $X^p-u$ over $F$.

\paragraph{The sign in degree two.}\label{nf:sign}
For $L=\Q(i)$ over $K=\Q$ take $S=\{\infty,2\}$ and
$b=\pm2^m$. Both places are nonsplit, so Lemma~\ref{nf:unit}
gives two classes of $S$-units up to norms of $S$-units.
Indeed $2=N(1+i)$, and $-1$ is excluded at the real place.
It is also excluded at $2$. Otherwise clearing denominators minimally
would give $a^2+c^2=-2^{2e}$ in $\Z_2$ with $e\ge0$. If $e=0$
the right side is $3$ modulo $4$, impossible for a sum of squares.
If $e>0$ the two squares must both be even, contradicting minimality.
Thus the two local tests on $S$-units give the same answer.
For Lemma~\ref{nf:T} one can take $T=\{5\}$, since $-1$ is a square
and $2$ is a nonsquare modulo $5$.

\newpage
\subsection{Chevalley and the two inequalities}\label{nf:chevalley}

What is the index that occurs in the older proofs? Imagine prescribing
a local norm class at each place, trivial outside a finite set.
Two prescriptions are equivalent if their quotient comes
from a single element of $K^\times$. The number of equivalence
classes is the index in question. For cyclic $L/K$ of degree $p$,
the \emph{first inequality} says that it is at least $p$ and the
\emph{second} that it is at most $p$. We use the modern numbering.
The older literature often reverses it~\cite[\S8, p.~25]{Conrad}.

In the letter to Hasse printed under 15 October 1935, Chevalley
describes how to use the lower bound to obtain the upper bound in
prime degree over a field containing $\mu_p$~\cite[pp.~44--45]{Letter}.
He compares relations between classes of prime ideals with relations
between their Frobenius elements in a compositum of cyclic extensions.
Artin and Tate~\cite[VI, \S6, p.~33]{AT} trace their Kummer proof
in \S3 of that chapter to \S9 of Chevalley's 1940 paper~\cite{Chevalley}.
For a detailed comparison we use Chevalley's own Nagoya
lectures~\cite[\S\S13--14]{Nagoya}.

\paragraph{Both inequalities in a finite calculation.}
Return to $K$ containing $\mu_p$ and to the set $S$ of the proof.
For $R\supseteq S$ finite put
\[
 D_v=K_v^\times/N_{L_w/K_v}L_w^\times,\qquad
 W_R=\prod_{v\in R}D_v,\qquad
 B_R=U_R(K)/N_{L/K}U_R(L).
\]
Here $w$ is any place above $v$. Let $f_R:B_R\to W_R$ take an $R$-unit
to its local classes and put $Q_R=W_R/f_R(B_R)$. The kernel consists
of $R$-units passing every local test, taken modulo norms of
$R$-units. The quotient $Q_R$ measures the failure of $R$-units to
give all local answers. If $t$ places of
$R$ do not split, Lemmas~\ref{nf:unit} and~\ref{nf:localnorm} and
the real sign test give $|B_R|=p^{t-1}$ and $|W_R|=p^t$. Hence
\[
             |Q_R|=\frac{|W_R|}{|B_R|}\,|\ker f_R|
                  =p\,|\ker f_R|.
\]
This gives the lower bound for every $R$. To get the upper bound
we need to choose $R$. Adding an arbitrary nonsplit prime adds
one exponent to the units but also one local test. A split prime
gives the extra exponent for free. The difficulty is to make the
new exponents give independent answers to the $p$-th power tests
at the old places.

Lemmas~\ref{nf:T} and~\ref{nf:inj} do this for $R=S\cup T$.
The $R$-units give $p^{2s-1}$ distinct classes in
$P=\prod_{v\in S} K_v^\times/K_v^{\times p}$, of order $p^{2s}$.
Since $P$ maps onto $W_R=W_S$, the index of their image in $W_R$
is at most $p$. Thus $|Q_R|=p$ and $\ker f_R=1$. The last assertion
is exactly what we needed to construct a norm of an $R$-unit.

\paragraph{Passing from finite lists to all places.}
Extending by trivial classes defines a map $Q_R\to Q_{R'}$ for
$R'\supseteq R$. Indeed an $R$-unit is a local norm outside $R$
since the extension there is unramified. The map is onto. At each
new place the valuation determines the class. By our choice of $S$
we can prescribe these valuations by an $R'$-unit and so remove
the new entries. For $R=S\cup T$ the map is therefore bijective,
since the target still has at least $p$ elements.

Every finite prescription occurs in some such $R'$, and every
equivalence is witnessed there after including the primes of the
element giving it. This proves that the index defined above is $p$.
In the language of idèles it is $[I_K:K^\times N_{L/K}I_L]$.
Indeed an idèle is a list of nonzero local elements which are units
outside a finite set. Taking local classes gives all finite prescriptions
and has kernel $N_{L/K}I_L$, since at unramified places units are
norms of units. For the deduction of the norm theorem in this
language see~\cite[VIII, Theorem~3.1]{Milne}.

\newpage
\subsection*{How the auxiliary primes are found}

Write $L=K(\sqrt[p]{a})$ as in Section~\ref{nf:aux}. The $S$-units
modulo $p$-th powers have dimension $s$. We need $s-1$ tests whose
common kernel is the line of $a$. A test at $v$ is reduction modulo
$v$ followed by passage to the quotient by $p$-th powers.

Chevalley~\cite[\S14, pp.~69--72]{Nagoya} adjoins the $p$-th roots
of all the $S$-units. In the resulting field $M$ he uses $s$ primes
corresponding to a basis of $\operatorname{Gal}(M/K)$. The first
$s-1$ correspond to a basis of $\operatorname{Gal}(M/L)$ and split
in $L$. Artin and Tate~\cite[VI, \S3, Lemma~3]{AT} start with
a basis $a,a_2,\ldots,a_s$ of the unit classes. For each $i\ge2$
they choose a prime detecting $a_i$ alone among these basis elements.
Milne~\cite[VII, Lemmas~6.2--6.3]{Milne} chooses a basis of
$\operatorname{Gal}(M/L)$ from the available Frobenius elements.
The subsequent test for an $R$-unit in Lemma~\ref{nf:inj} is the
prime-degree case of his Proposition~6.10.

Why do these choices give the same condition? Let $v\notin S$ with
$q=|k_v|$. For each $S$-unit $u$ the polynomial $X^p-u$ has unit
discriminant at $v$, so $M/K$ is unramified there.
Take $z^p=u$ in $M$. The Frobenius $\varphi_v$
acts on the residue field above $v$ by raising to the $q$-th power.
Hence
\[
        \varphi_v(z)/z\in\mu_p,\qquad
        \overline{\varphi_v(z)/z}=\bar u^{(q-1)/p}.
\]
Reduction is injective on $\mu_p$. Thus $\varphi_v$ fixes $z$
exactly when $\bar u$ is a $p$-th power. Testing a basis of
$\operatorname{Gal}(M/L)$ asks whether $z\in L$.
In Lemma~\ref{nf:T} we start each step with a class $u$ still
undetected and outside the line of $a$. We need only the single
extension $L(\sqrt[p]{u})/L$ and the bound of Lemma~\ref{nf:find}.

\paragraph{A finite version of Chevalley's approximation argument.}
To see exactly what the count replaces, we give the approximation
argument of~\cite[\S13, Corollary~2 to Theorem~13.1]{Nagoya}
in our notation (compare~\cite[VII, 4.5--4.7]{Milne}
and~\cite[Claim~23.6]{MIT}). Take a cyclic extension $H/F$ of
degree $p$ with $\mu_p\subset F$, as in the application of
Lemma~\ref{nf:find}. Enlarge the excluded set to $S_0$ satisfying
the conditions of Section~\ref{nf:global} for $H/F$.

For each tuple of local $p$-th power classes at $S_0$ choose
$x\in F^\times$ representing it. This is a finite list.
At finite places choose a valuation $0\le j<p$ and a unit $c$
modulo $\pi^{2\ord_v(p)+1}$ by Lemma~\ref{nf:powers}.
Prescribe $x\equiv\pi^j c\bmod\pi^{j+2\ord_v(p)+1}$.
The Chinese remainder theorem gives a coset of an integral ideal.
Any required real signs occur in this coset. Indeed it is a
translate of a full lattice in the space of embeddings. Take a
point with the desired signs, subtract the translation and approximate
its coordinates in a lattice basis by integers to within one.
After restoring the translation,
the error in each embedding is bounded by the sum of the absolute
values of the basis elements there. Choose the initial real
coordinates larger in absolute value than this bound.

Include in $R_0$ the places of $S_0$ and the prime divisors of all
the chosen $x$. Use the groups of the preceding page for $H/F$.

If every added prime split in $H$, then $W_{R_0}=W_{S_0}$.
The chosen $R_0$-units would give every class there, since local
$p$-th powers are norms. This contradicts $|Q_{R_0}|\ge p$.
Factoring the chosen elements therefore supplies a finite list
containing a nonsplit prime.

For example, return to $\Q(i)/\Q$ on page~\pageref{nf:sign}.
The $S_0$-units for $S_0=\{\infty,2\}$ give only the diagonal
in the two local norm quotients. The integer $-7$ has negative
sign and is a square at $2$ since it is $1\bmod 8$. If $7$ split,
adjoining it to $S_0$ would add no local test, but the new unit
$-7$ together with the diagonal would give all four answers.
Thus $7$ is nonsplit.

The bound in Lemma~\ref{nf:find} comes directly from integral
bases and the excluded primes, before computing any unit group or
local norm index for $H/F$. In fact the counting proof works for
every finite extension $H/F$ of degree greater than one. Complete
splitting alone supplies the two primes of residue degree one that
are used to record a pair.

\newpage
\section{From norms to splitting}\label{app:split}

Why do we need the norm theorem over intermediate fields, even
to study algebras over $\Q$? The answer is the descent in the
proof below. A central simple algebra $A$ over $k$ is \emph{split}
if it is isomorphic to a full matrix algebra over $k$. Write
$A_F=A\otimes_k F$. We first descend a given splitting through
one cyclic extension. We then show how to combine splittings
over several fields by taking quotients of modules.

\begin{proposition}\label{split:step}
Let $E/F$ be cyclic of prime degree $p$ over a number field $F$.
If $A$ splits over $E$ and over every completion of $F$, it
splits over $F$.
\end{proposition}
\begin{proof}
Identify $A_E$ with $M_m(E)$. The action $1\otimes\sigma$ of a
generator becomes
\[
             X\longmapsto C\sigma(X)C^{-1},\qquad C\in{\rm GL}_m(E),
\]
where $\sigma$ acts entrywise. Indeed after undoing entrywise
conjugation we have an $E$-automorphism of a matrix algebra. This
is a change of basis. For the images $f_{ij}$ of the matrix units
take a nonzero vector $v$ in the image of $f_{11}$. The $f_{i1}v$
form the required basis, as applying $f_{1j}$ shows.

On column vectors put $T(v)=C\sigma(v)$. Since $T^p$ commutes
with every matrix, it is $bI$ for $b\in E^\times$. Commuting
with $T$ gives $\sigma b=b$. At a place of $F$ with a single
extension to $E$, a local splitting gives a second matrix
description in which the action is entrywise conjugation. After
the corresponding basis change, $T$ therefore has the form
$c\sigma$ for a local scalar $c$, since the two operators induce
the same action on matrices. Taking $p$-th powers gives $b=N(c)$.
At a split place every scalar is a norm.

Theorem~\ref{nf:main} supplies $y\in E^\times$ of norm $b$.
Replace $T$ by $y^{-1}T$. Its action on matrices is unchanged
and now $T^p=1$. The fixed vectors span $E^m$ over $E$. Indeed
for any column $v$ and a generator $\alpha$ of $E/F$, the columns
$\sum_{i=0}^{p-1} T^i(\alpha^j v)$ for $0\le j<p$ are fixed.
The Vandermonde matrix on the conjugates of $\alpha$ expresses
$v$ in their span. In a basis of fixed vectors the fixed matrices
are exactly $M_m(F)$, and these identify with $A$.
\end{proof}

\paragraph{Finding a first splitting field.}
Suppose now that $A$ over a number field $k$ splits at every place.
At an infinite place we get $A_\C\simeq M_d(\C)$, so $\dim_k A=d^2$.
We describe how to find a finite Galois splitting field using only
arithmetic over number fields. For $x\in A$ write $L_x$ for left
multiplication on $A$ and put
\[
       P(x)=\det\bigl(\Tr(L_{x^{i+j}})\bigr)_{0\le i,j<d}.
\]
This polynomial in the coordinates of $x$ has degree at most $d(d-1)$.
On a diagonal matrix with distinct entries $\lambda_i$ it is $d^d$
times the square of the Vandermonde determinant on the $\lambda_i$,
since left multiplication acts on each of the $d$ columns.
Thus $P$ is nonzero. We use the following finite search twice.
A nonzero polynomial of degree at most $r$ in each variable has a
nonzero value on the grid $\{0,\ldots,r\}$ in each variable, by
univariate interpolation one variable at a time.

Choose $x\in A$ with $P(x)\ne0$. Then $1,x,\ldots,x^{d-1}$ are
independent, since a relation would give a relation on the rows.
By Cayley--Hamilton over $\C$ and row reduction over
$k$ we can express $x^d$ in this basis of $k[x]$. The resulting
monic polynomial $f$ of degree $d$ is separable. Indeed a nonzero
nilpotent in $k[x]$ would pair to zero with every power of $x$
under the trace pairing, contradicting $P(x)\ne0$.
Take the splitting field $D$ of $f$ and extend the embedding of $k$
in $\C$ to $D$. In $D[x]\simeq D^d$ take the idempotent $e$ of
one factor. In the complex matrix algebra
the $d$ orthogonal idempotents have positive ranks summing to $d$,
so each has rank one. Thus $A_D e$ has dimension $d$ and left
multiplication identifies $A_D$ with $\operatorname{End}_D(A_D e)$.
Both statements can be checked after extension to $\C$ since ranks
are unchanged. This gives the splitting by linear equations over $D$.

\newpage
\subsection*{Combining splittings by the Euclidean algorithm}

A splitting over a field of degree $m$ gives an $A$-module of
dimension $dm$ over $k$, by viewing the columns over that field
as vectors over $k$. We would like to subtract two such dimensions.
For this we must put the smaller module inside the larger one.

\begin{lemma}\label{split:inject}
Let $k$ be a field with effective arithmetic in which we can choose
arbitrarily many distinct elements. Let a
splitting $A_D\simeq M_d(D)$ be given over an extension field $D$.
For finite-dimensional left $A$-modules $V,W$ with
$\dim_k V\le\dim_k W$ we can construct an injective $A$-linear
map $V\to W$.
\end{lemma}
\begin{proof}
Over $D$ use the matrix units $e_{ij}$. For any $M_d(D)$-module $U$
we have
\[
        U=\bigoplus_{i=1}^d e_{ii}U,\qquad
        e_{i1}:e_{11}U\xrightarrow{\ \sim\ }e_{ii}U
        \quad\text{with inverse }e_{1i}.
\]
Each basis vector $v$ of $e_{11}U$ therefore gives one copy of
the column module, spanned by the $e_{i1}v$. Comparing dimensions
shows that $V_D$ embeds in $W_D$ by matching copies.

Over $k$ compute a basis $f_1,\ldots,f_s$ of
$\operatorname{Hom}_A(V,W)$ by solving $f(av)=af(v)$ on bases of
$A$ and $V$. Row reduction gives the same basis of solutions over
$D$. Thus if $r=\dim_k V>0$, some $r\times r$ minor of
\[
                       X_1 f_1+\cdots+X_s f_s
\]
is a nonzero polynomial, since the injection over $D$ makes one
such minor nonzero. Each minor has degree at most $r$. Try $r+1$
distinct elements of $k$ for each coefficient, testing the rank.
Interpolation ensures success. For $r=0$ take the zero map.
\end{proof}

\begin{theorem}\label{split:main}
If a central simple algebra $A$ of dimension $d^2$ over a number
field $k$ splits at every place, one can construct an isomorphism
$A\simeq M_d(k)$.
\end{theorem}
\begin{proof}
Start with the Galois splitting field $D$ constructed above.
If $D=k$ we are done. Otherwise put $G=\operatorname{Gal}(D/k)$ and $g=|G|$.
For each prime $p\mid g$ let $F_p$ be the fixed field of a
Sylow $p$-subgroup. Its degree $m_p=[F_p:k]$ divides $g$ and
is prime to $p$. Hence $\gcd_{p\mid g}m_p=1$.

A composition series of the subgroup gives a tower from $F_p$ to
$D$ of cyclic extensions of degree $p$. Local splittings extend
to every intermediate field. Proposition~\ref{split:step} now
gives splittings down the tower to $F_p$. This is where we need
the norm theorem over arbitrary number fields, even for $k=\Q$.

We have obtained $A$-modules of dimensions $dm_p$. Given two
dimensions $a\le b$, use Lemma~\ref{split:inject} and take the
quotient by the image. Its dimension is $b-a$, and its action
matrices are computed by extending a basis of the image. Repeated
subtraction, discarding zero modules, gives a module $V$ of
dimension $\gcd_p(dm_p)=d$. The action $A\to\operatorname{End}_k(V)$
is injective since its kernel is a proper two-sided ideal and $A$
is simple. Both dimensions are $d^2$, so this is the desired
isomorphism.
\end{proof}

For example, if $g=12$, the fixed fields of the Sylow subgroups
have degrees $3$ and $4$. After the two descents we have modules
of dimensions $3d$ and $4d$. A single injection of the first into
the second gives the desired $d$-dimensional quotient.

\newpage
\subsection*{The historical connection}

Theorem~\ref{split:main} is the injectivity part of the
Albert--Brauer--Hasse--Noether theorem. In terms of the Brauer
group it says that the map
\[
                     \Br(k)\longrightarrow\prod_v\Br(k_v)
\]
is injective. The map sends a class to its scalar extensions at all
places of $k$. Its kernel consists of classes which split everywhere
locally, and we have constructed a global splitting for each of them.
For the kernel we can use the full product. Describing which families
of local invariants occur requires a separate argument.

Hasse proved the norm theorem for arbitrary cyclic degree in
1931~\cite{Hasse}. In the enclosure to her letter of 8 November
1931, Noether isolated the descent step of Proposition~\ref{split:step}
and observed that the Hilbert--Furtwängler norm theorem in prime
degree sufficed. Her letter of 10 November gives the short argument
using the fixed field of a Sylow subgroup~\cite{Noether}. Hasse
combined Brauer's Sylow argument with Noether's descent in the
joint proof~\cite{BHN}. See Roquette~\cite[\S4.2, pp.~14--17]{Roq}.
The historical link is the use of the prime-degree norm theorem
over successive number fields. The count of pairs in this note
gives a way of supplying that input.

\end{document}